\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{lmodern,amssymb}
\usepackage[width=150mm,height=238mm,hcentering,headsep=6mm,footskip=11mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,61,98}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,
  urlcolor=inkblue,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Mod}{\cA_{g,\delta}}

\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}

\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Gr}{Gr}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.99\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip5pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\makeatother
\title[Jacobian quotients, gonality and zero-cycles]
{Jacobian quotients of abelian covers,\\ gonality and zero-cycles on abelian varieties}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{3 January 2027}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
  pdftitle={Jacobian quotients of abelian covers, gonality and zero-cycles on abelian varieties}}
\begin{document}

\begin{abstract}
Let $A$ be a very general complex abelian variety of dimension $g$.
If an orbit of effective zero-cycles of degree $n$ under rational
equivalence on a power of $A$ contains a subvariety of dimension
$d>0$, then $n\geq d+1+\lceil(g-1)(g-2)/4\rceil$. In particular
every curve mapping nontrivially to such a power has gonality at
least $2+\lceil(g-1)(g-2)/4\rceil$. The argument uses a contact form
on a space of abelian logarithms and the mixed Ax--Schanuel theorem.
For $2\leq k\leq g$ with $\binom{g-k+1}{2}\geq k$, a divisor
whose $k$-th power vanishes in the rational Chow ring is torsion.
A very general Jacobian of genus $g\geq4$ has the same property
for squares. For a very general curve $C$ of genus $g\geq2$, the
covering gonality of $J(C)$ and of each symmetric product $C^{(k)}$
with $1\leq k\leq g$ equals $\operatorname{gon}(C)=\lfloor(g+3)/2\rfloor$.
For $k>g$ the covering gonality of $C^{(k)}$ is one.
We also answer Petersen's question over the complex numbers.
For each polarization type, the $g$-dimensional quotients of
Jacobians of abelian Galois covers of the projective line lie in a
countable union of closed subvarieties of dimension at most $2g-1$.
The sharp bound for groups of odd order is $g$. Both bounds are attained.
\end{abstract}
\maketitle

\section{Introduction}

A pencil on a curve in an abelian variety $A$ gives a family of
rationally equivalent zero-cycles on $A$. Conversely, if the curve
generates $A$, its Jacobian maps onto $A$. We study both descriptions
as $A$ varies in moduli. They give bounds for the gonality of curves
and for the dimension of the locus of Jacobian quotients with
prescribed monodromy on the source curve.

Fix a polarization type $\delta$ in dimension $g\ge1$. Write
$\Mod$ for the moduli space of polarized abelian varieties of this
type over $\C$, of dimension $N_g=g(g+1)/2$. Throughout, very general
means outside a countable union of proper closed algebraic
subvarieties. Curves are smooth, projective and connected unless
otherwise specified. The gonality of a curve is the least degree of
a nonconstant map to $\PP^1$.

\subsection{Rational equivalence and gonality}
For an abelian variety $X$, an orbit of degree $n$ is a fiber of
the set map
\[
 c_n:X^n\longrightarrow\CH_0(X)_\Q,\qquad
          (x_1,\ldots,x_n)\longmapsto\sum_{j=1}^n[x_j].
\]
The cycles are effective with integral multiplicities. We take
rational coefficients in the Chow group. In particular our bounds
hold for integral rational equivalence as well. The dimension of
an orbit is the largest dimension of a locally closed algebraic
subvariety it contains. Ordering the points does not change this
dimension, since $X^n\to\Sym^n X$ is finite.

\begin{theorem}\label{thm:quadratic}
Let $A$ be very general in $\Mod$ and put $X=A^a$ for any $a\ge1$.
If an orbit of degree $n$ on $X$ contains a subvariety of dimension
$d>0$, then
\begin{equation}\label{eq:quadratic-intro}
              n\ \geq\ d+1+\left\lceil\frac{(g-1)(g-2)}4\right\rceil .
\end{equation}
In particular, for every curve $C$ mapping nontrivially to $X$,
\[
             \gon(C)\ \geq\ 2+\left\lceil\frac{(g-1)(g-2)}4\right\rceil .
\]
Every dominant rational map $X\dashrightarrow\PP^{ag}$ has degree at
least $ag+1+\lceil(g-1)(g-2)/4\rceil$.
\end{theorem}

Voisin \cite{Vo} obtained a uniform upper bound on orbit dimensions
and a lower bound for gonality that grows with $g$. Martin
\cite[Theorem 4.6 and Corollary 4.7]{Ma} excluded positive-dimensional
orbits of degree $n\ge3$ for $g\ge2n-2$. Colombo, Martin, Naranjo and
Pirola \cite[Theorem 1.1]{CMNP} proved $n\ge d+(g+1)/2$ on $A$ for
$g\ge3$, with $d\le g$ required for odd $g$. For $d=1$ our bound gives
$7$, $20$ and $88$ for $g=6,10,20$, respectively.

The argument also applies to subvarieties of moduli. Call an
irreducible subvariety $S\subset\Mod$ \emph{Hodge generic} if the
very general member has Mumford--Tate group $\mathrm{GSp}_{2g}$.
For $A$ very general in such an $S$, we prove
\[
                       \dim S+2d\le 2g+2n-3
\]
in Theorem~\ref{thm:varorbits}. Even in the case of pencils this
dimension estimate is sharp in a range of degrees.

\begin{theorem}\label{thm:hurwitz}
Suppose $S\subset\Mod$ is Hodge generic. If a very general member
admits a nonconstant map from a curve of gonality at most $n$,
where $n\ge2$, then
\[
                         \dim S\le 2g+2n-5 .
\]
Equality is attained for every $\delta$ if $g\ge2n-2$.
For a very general curve $C$ of genus $g\ge2$, every positive
power of $J(C)$ has covering gonality $\gon(C)=\lfloor(g+3)/2\rfloor$.
\end{theorem}

Here covering gonality is the least gonality of a curve through a
general point, computed on its normalization. On an abelian variety,
translations make the choice of point immaterial. The Hodge hypothesis in the dimension
estimate matters. Products of an elliptic curve and a varying
$(g-1)$-fold contain a curve of gonality two and can vary in
$1+N_{g-1}$ dimensions.

For a very general curve $C$ of genus $g\ge2$, Theorem~\ref{thm:hurwitz} determines
the covering gonality of every symmetric product $C^{(k)}$.
It equals $\gon(C)$ for $1\le k\le g$ and is one for $k>g$
(Corollary~\ref{cor:symmetric}). In particular, the answer to the
question of Bastianelli and Picoco \cite[Remark 3.8]{BP} for $k=g$
and $g\ge5$ is affirmative.

We give a separate argument using first order variation that also
controls \emph{where} representatives occur. Call a tuple normalized
if $\sum_j x_j=0$ in $X$. Write $M_n(X)$ for the normalized tuples
whose orbit has positive dimension, and $Z_n(X)$ for the union of
their coordinate projections. A dimension bound on a set means
containment in a countable union of closed algebraic subvarieties,
each satisfying the bound. The same convention applies to
codimension bounds. There is no restriction on the dimension of
the Zariski closure of the union.

\begin{theorem}\label{thm:orbits}
Let $A$ be very general in $\Mod$ and $X=A^a$, $a\ge1$.
\begin{enumerate}
\item If $n<g$, every orbit of degree $n$ on $X$ is countable.
\item $M_g(X)$ has dimension at most $g-1$ in $X^g$.
\end{enumerate}
In particular $\dim Z_n(A)\leq n-1$ for all $n$.
\end{theorem}

The first assertion for $a=1$ is Martin's Conjecture~5.9
\cite[version 2, p.~26]{Ma}. The last assertion is Voisin's
Conjecture~6.2 \cite[pp.~329--330]{Vo}. For $n>g$ it follows from
$\dim A=g$. The assertion about $M_g$ includes representatives
lying on no moving component of their orbit. For $g\ge6$ the
stronger bound \eqref{eq:quadratic-intro} makes $M_g$ empty.

\subsection{Powers of divisors}
Voisin \cite[Theorem 1.2]{Vo26} proves that on a very general abelian
variety of dimension at least four, or on a very general Jacobian of
genus four, a class in $\operatorname{Pic}^0$ with square zero in the
Chow ring is torsion. The following theorem proves the extensions
proposed in \cite[Remarks 1.4 and 1.5]{Vo26}.

\begin{theorem}\label{thm:powers}
Let $X=A^a$, $a\ge1$. In either of the following cases a divisor
class $D\in\operatorname{Pic}(X)$ with $D^k=0$ in $\CH^k(X)_\Q$
is torsion.
\begin{enumerate}
\item $A$ is very general in $\Mod$, $2\le k\le g$ and
$\binom{g-k+1}{2}\ge k$. In particular this holds for $g\ge2k$.
\item $A$ is the Jacobian of a very general curve $C$ of genus
$g\ge4$ and $k=2$.
\end{enumerate}
\end{theorem}

For $D\in\operatorname{Pic}^0(C)$ the square in the second assertion
can equivalently be tested on $\Sym^2 C$ by \cite[Lemma 1.1]{Vo26}.
We also show that on powers of a very general abelian $g$-fold,
every effective representative of $n[0]$ is supported on torsion
points for $1\le n\le\binom{g-1}{2}$ (Corollary~\ref{cor:origin}).
This gives the order of growth suggested in \cite[Remark 1.6]{Vo}
for countability, with a description of every representative.
For small degrees we determine when any two effective cycles are
rationally equivalent over $\Q$ (Corollary~\ref{cor:small}).

The Hodge group alone cannot ensure the conclusion about squares.
On a hyperelliptic curve embedded in its Jacobian using a Weierstrass
point, each Abel point $x$ satisfies $[x]+[-x]=2[0]$. Translating by
$x$ gives $[2x]-2[x]+[0]=0$. For nontorsion $x$ this gives a
nontorsion divisor class of square zero by \cite[Lemma 3.18 and
Remark 3.21]{Vo26}. The hyperelliptic locus is Hodge generic
and has dimension $2g-1$, exactly where the lower bound for the
second moment in Theorem~\ref{thm:moments} becomes zero.

\subsection{Jacobian quotients}
Petersen \cite[Remark 1.2(2)]{Pe} asked whether every simple abelian
variety is a quotient of the Jacobian of an abelian Galois cover of
the line, singling out the complex case. His question arose from
an infinite rank theorem over Hilbertian fields. We give a negative
answer over $\C$. A quotient means a surjective homomorphism, with
no condition on the polarizations or the kernel. Covers may ramify.

\begin{theorem}\label{thm:abel}
The locus in $\Mod$ of quotients of $J(C)$, for all finite abelian
Galois covers $C\to\PP^1$, has dimension at most $2g-1$. The bound is
sharp for every $\delta$. The degree, the genus of $C$ and the number
of branch points are unrestricted.
\end{theorem}

The distinction between quadratic characters and the others determines
the extremal dimension.

\begin{theorem}\label{thm:odd}
For abelian Galois covers of $\PP^1$ of odd order the sharp dimension
bound is $g$, attained already by cyclic cubic covers. The same upper
bound applies for arbitrary finite abelian groups if the part of
the Jacobian supported on characters of order greater than two maps
onto the quotient.
\end{theorem}

Theorem~\ref{thm:strata} gives the sharp bound for every possible
dimension of the image of this part.

For $g\geq3$ a very general $A$ is simple and $2g-1<N_g$. Thus every
map from any such $C$ to $A$ is constant. Even the Jacobian of a very
general curve of genus $g\geq3$ is excluded as a quotient, by Torelli
and $3g-3>2g-1$.

\begin{theorem}\label{thm:pencil}
Let $n\geq2$. The locus in $\Mod$ of quotients of $J(C)$ for curves
admitting a nonconstant map to $\PP^1$ of degree at most $n$ has codimension at least
\[
                 \binom{\max\{g-n+1,0\}}{2}.
\]
Consequently every curve mapping nontrivially to a power of a very
general abelian $g$-fold has gonality at least $g$.
\end{theorem}

For $n=2$ the dimension bound $2g-1$ in the principally polarized
case is due to Naranjo and Pirola \cite[Theorem 1.4]{NP}. They ask
immediately afterwards about higher gonality. Theorem~\ref{thm:pencil}
gives a bound for every $n$. For $n=3$ it gives $3g-3$ when $g\geq2$.
For $(g,n)=(4,3)$ equality holds. A general canonical curve of genus
four lies on a smooth quadric in $\PP^3$, whose rulings give pencils
of degree three. Its Jacobian locus has dimension nine by Torelli,
and the isogenies in Section~\ref{sec:gal} give the same dimension
for every polarization type.

Colombo, Naranjo and Pirola \cite[Theorem 1.1]{CNP} obtained the
$2g-1$ bound for a generating curve in the second Voisin set.
Theorem~\ref{thm:abel} keeps the same bound for abelian groups of
arbitrarily large exponent.

\subsection{The two estimates}
Sections~\ref{sec:period}--\ref{sec:gal} use the differential of the
period map. For a pencil, the differentials from the quotient generate
a bundle of rank at most $n-1$ on the line. For a Galois cover we
work with a pair of multiplicity bundles. The orthogonal projection
onto the quotient and the deck group can fail to commute. The algebra
they generate supplies the required pairings. We then construct
families attaining the bounds, including the cases where characters
of order two and of higher order both contribute.

Section~\ref{sec:trace} gives a trace identity for rational equivalence.
We first use it on a curve to obtain Theorem~\ref{thm:orbits}.
For the quadratic bound we vary two representatives independently
in a common orbit over moduli. Their two traces agree on every
local submanifold where the periods of a two-dimensional space of
one-forms are fixed. The resulting relation among abelian logarithms
defines a map tangent to a contact distribution. Its fibers are
constrained by Gao's mixed Ax--Schanuel theorem \cite{GaoAS}.
We exclude fibers at fixed periods using the primitive part of
$H^2(A,\Q)$. The contact estimate of Section~\ref{sec:contact}
works for any number of fixed forms. This gives a bound for higher
moments of a rational equivalence, from which we deduce
Theorem~\ref{thm:powers}.

The same estimate applies to the Galois conjugates of an algebraic
point on the generic abelian variety. Let $K$ be the function field
of a connected finite \'etale cover of a fine moduli space of type
$\delta$ with full level structure. If $g\ge4$ and $P$ is a
nontorsion point on the geometric generic fiber, then
\[
                        [K(P):K]\ge1+\binom{g-1}{2}.
\]
In Section~\ref{sec:genericpoints} we prove this by replacing
the trace identity for rational equivalence with a vanishing
statement for a vector valued modular form.

\section{Period forms and algebraic families}\label{sec:period}

Work over a smooth complex parameter space $S$, and trivialize the
rational cohomology local systems on a simply connected analytic open
set. For a curve or a polarized abelian variety $Y$ in the family put
$H_Y=H^1(Y,\Q)$, $U_Y=H^{1,0}(Y)$, and write $Q_Y$ for the alternating
polarization on $H_Y$. For $\xi\in T_sS$ set
\begin{equation}\label{eq:period}
 D_{Y,\xi}:U_Y\longrightarrow H_{Y,\C}/U_Y,\qquad
 P_{Y,\xi}(v,w)=Q_Y(D_{Y,\xi}v,w).
\end{equation}
Here $D$ differentiates a local section of the Hodge bundle with value
$v$, modulo $U_Y$. The subspace $U_Y$ is Lagrangian. Differentiating
this condition gives the symmetry of $P$, and the pairing with $U_Y$
detects all of $D$. In particular the kernel in $T_sS$ is independent
of the chosen flat polarization. For abelian varieties the period domain
is open in the Lagrangian Grassmannian. With a fine level structure
the rank of the moduli map is therefore the dimension of the space of
forms $P_{Y,\xi}$ as $\xi$ varies.

For a curve the formula becomes
\begin{equation}\label{eq:curve}
 P_{C,\xi}(\omega,\eta)=\ell_\xi(\omega\eta),\qquad
 \ell_\xi\in H^0(C,\omega_C^{\otimes2})^\vee .
\end{equation}
Indeed, on a disc $\Delta$ in the direction $\xi$ the connecting map for
\begin{equation}\label{eq:KS}
 0\longrightarrow\OO_Y\,dt\longrightarrow
 \Omega^1_{\mathcal Y}|_Y\longrightarrow\Omega^1_Y\longrightarrow0
\end{equation}
is $D_{Y,\xi}$ under $H_{Y,\C}/U_Y=H^1(Y,\OO_Y)$, up to a common
sign convention. In local product charts the differences of lifts
are contractions with the vector fields comparing the charts to first
order. This computes both the variation of type and the connecting map.
For a curve, pairing these contractions with $\eta$ by Serre duality
pairs the Kodaira--Spencer class with $\omega\eta$, giving
\eqref{eq:curve}. We use the same convention on all summands.

A quotient $J(C)\to A$ induces a flat Hodge injection
$j:H_A\hookrightarrow H_C$. The restriction $j^*Q_C$ is a polarization,
and $jH_A$ and its $Q_C$-orthogonal complement are flat Hodge summands.
In particular
\begin{equation}\label{eq:row}
 P_{C,\xi}(jv,jU_A)=0
 \quad\Longrightarrow\quad D_{A,\xi}v=0
 \quad\Longrightarrow\quad P_{C,\xi}(jv,U_C)=0 .
\end{equation}
The same assertions apply to a flat Hodge injection into a direct sum
of curve cohomologies, using the sum of the polarizations.

\subsection{Passage from families to loci}\label{sub:spread}
Here and below the algebraic data can be put in countably many families
of finite type. We give details to specify the scope of this reduction.
Use a fine level for the polarized abelian varieties and the open
loci parametrizing smooth connected curves in Hilbert schemes. A marked point may be added
on each curve to form Abel maps. The relative Jacobians and all the
other abelian schemes are projective locally on the base. Use graph
Hilbert schemes for morphisms, enumerating the Hilbert polynomials.
The graph condition is open. The group laws, the relations giving a
deck action, and compatibility of the maps are constructible conditions
on the parameters, by testing equality fiberwise. Faithfulness and
surjectivity are constructible as well, the latter by dimension of the
image. For a map invariant under a faithful finite group action it
suffices to impose that its degree is the order of the group. These
conditions allow arbitrary branch divisors. Finite groups, dimensions,
degrees and polynomials run through countable sets.

Stratify the resulting spaces into smooth irreducible locally closed
varieties and work with the actual families there. On each stratum
the dimension of the closure of the moduli image equals the rank at a
general point, by generic smoothness in characteristic zero. A nonempty
analytic open set meets this rank locus. Forgetting level is finite.
These observations justify taking the countable union of the individual
image closures. We will specify the additional data for rational
equivalence in Section~\ref{sec:trace}.

We also recall why a very general $A$ has $\End(A)=\Z$. In marked
coordinates each nonscalar rational matrix preserves the Hodge plane
on a proper analytic subset. Otherwise it preserves every Lagrangian,
by density in the Grassmannian of Lagrangians, hence every line by
intersection. To see the algebraic countability assertion, parameterize
integral endomorphisms by graphs as above. Being scalar is constant
on each connected smooth stratum, by flatness. A dominant stratum with
a nonscalar endomorphism would yield such an endomorphism on an open
set of marked periods, by a local analytic section at a submersion
point. This is impossible. Poincar\'e reducibility now implies simplicity.

\section{Pencils and products of sections}\label{sec:bundles}

For integers $d\geq1$ and $a\geq0$ put
\[
 F_d(a)=N_a-\binom{\max\{a-d,0\}}{2}
       =\sum_{j=1}^a\min\{j,d+1\}.
\]
This function is increasing and superadditive in $a$. The following
observation explains the shift by one in the binomial coefficient.

\begin{lemma}\label{lem:rows}
Let $E$ be a bundle of rank $r$ generated by a space $V$ of dimension
$a$ on a smooth projective curve. If $a>r$, a general subspace
$W\subset V$ of dimension $r+1$ generates $E$. A space of symmetric
forms on $V$ determined by their restrictions to $W\times V$ has
dimension at most $F_r(a)$.
\end{lemma}
\begin{proof}
For a fixed point, failure of $r+1$ sections to span has codimension
two in the space of choices, by surjectivity of evaluation and the
determinantal codimension for $r$ by $r+1$ matrices. Allowing the point
to vary costs at most one dimension. The forms vanishing on $W\times V$
are precisely the symmetric forms on $V/W$, of dimension
$\binom{a-r}{2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pencil}]
Work in a family with a map $q:C\to\PP^1$ of degree $l\leq n$.
Write $V=jU_A$. Let $E$ be the image sheaf of evaluation
$V\otimes\OO_{\PP^1}\to q_*\omega_C$. It is a vector bundle since it
is torsion free. We always use the image sheaf itself, even at points
where it is not saturated. The trace $q_*\omega_C\to\omega_{\PP^1}$
is evaluation at $1$ under finite flat duality, hence is onto.
Every global differential has trace zero, so $r=\rk E\leq l-1$.

We may assume $r<g$. Take $W$ as in Lemma~\ref{lem:rows}. There is an
exact sequence
\[
 0\longrightarrow\bigwedge^2 W\otimes\OO_{\PP^1}
 \longrightarrow W\otimes E\longrightarrow\Sym^2 E\longrightarrow0.
\]
The first map sends $v\wedge w$ to $v\otimes w-w\otimes v$, with the
second factors evaluated. Exactness follows on fibers since the
evaluation kernel is a line. As $H^1(\PP^1,\OO)=0$, products of $W$
with $H^0(E)$ span $H^0(\Sym^2E)$. Multiplication into
$q_*\omega_C^{\otimes2}$ followed by \eqref{eq:curve} defines a
functional on this last space. If the period form vanishes on
$W\times V$, it vanishes on $W\times H^0(E)$ by \eqref{eq:row}.
The functional is then zero. Lemma~\ref{lem:rows} bounds the moduli
rank by $F_r(g)\leq F_{n-1}(g)$. Section~\ref{sub:spread} gives the
claim on moduli points.

A nonconstant map to a power has a nonconstant coordinate. If $A$ is
simple, the induced homomorphism from the Jacobian is onto.
For $n<g$ the displayed codimension in the theorem is positive.
A rational curve has no nonconstant map to an abelian variety, which
also deals with the small values of $g$.
\end{proof}

For two bundles the following variant will allow us to use opposite
characters even if the two spaces of differentials are unrelated as
linear series.

\begin{lemma}\label{lem:products}
On $\PP^1$ let $V\subset H^0(E)$ and $W\subset H^0(F)$ be generating
spaces of dimensions $a,b$ and let $r,s$ be the ranks. Consider a
linear space of functionals $L$ on $H^0(E\otimes F)$ satisfying
\begin{align*}
 L(vW)=0&\ \Longrightarrow\ L(vH^0(F))=0 &&(v\in V),\\
 L(Vw)=0&\ \Longrightarrow\ L(H^0(E)w)=0 &&(w\in W).
\end{align*}
Then their restrictions to $V\times W$ span a space of dimension at
most $rb+sa-rs$. If $V,W$ are identified with the same space of
dimension $a$ and the restrictions are symmetric, the bound
$F_{\max(r,s)}(a)$ also holds.
\end{lemma}
\begin{proof}
Choose $V_0,W_0$ of dimensions $r,s$ giving generically invertible
evaluations with disjoint degeneracy loci. Choose the first generally
and then require the second to span at the finitely many exceptional
points of the first. There is an exact sequence
\begin{equation}\label{eq:products}
 0\to V_0\otimes W_0\otimes\OO
 \to (V_0\otimes F)\oplus(E\otimes W_0)
 \to E\otimes F\to0 .
\end{equation}
Use the difference of the two evaluations followed by the sum. At
each point one evaluation is invertible. Again the last map is onto
on global sections. Thus vanishing on $V_0\times W$ and $V\times W_0$
implies vanishing everywhere, and these rows and columns cost
$rb+sa-rs$ entries. In the symmetric case take a common general
subspace of dimension $\max(r,s)+1$ if this is at most $a$.
It generates both bundles by Lemma~\ref{lem:rows}. Choose both $V_0$
and $W_0$ inside it and apply the same lemma. Otherwise the bound is
automatic.
\end{proof}

\section{Galois covers and arbitrary quotients}\label{sec:gal}

For a finite group $G$ put $d(G)=\max_\tau\dim\tau$, over irreducible
complex representations. We prove a bound that also allows a pencil
on the base of a Galois cover.

\begin{theorem}\label{thm:gal}
Suppose $q:C\to B$ is Galois with group $G$ and $B$ admits a finite map
$p:B\to\PP^1$ of degree $e$. The locus of $g$-dimensional quotients
of $J(C)$ in $\Mod$ has dimension at most $F_{e d(G)}(g)$.
\end{theorem}

\subsection{The projection and the group}
In a family let $P$ denote the $Q_C$-orthogonal projector onto $jH_A$.
Let $R$ be the unital rational algebra acting on $H_C$ generated by
$P$ and $G$, using inverse pullback for a left action. It consists of
flat Hodge operators. Its adjoint involution $\dagger$ for $Q_C$
satisfies $P^\dagger=P$ and $\gamma^\dagger=\gamma^{-1}$ for
$\gamma\in G$. We may also add other flat rational Hodge operators
together with their adjoints.

The algebra $R_\C$ is semisimple. Indeed, at one fiber the positive
Hodge Hermitian metric has adjoint $a\mapsto\bar a^\dagger$ on
$R_\C$, since the real generators are Hodge operators. Invariant
subspaces have invariant orthogonal complements, and the representation
is faithful. In fixed coordinates we thus have
\begin{equation}\label{eq:blocks}
 \begin{aligned}
 H_{C,\C}&=\bigoplus_i S_i\otimes T_i,&
 U_C&=\bigoplus_i S_i\otimes U_i,\\
 R_\C&=\prod_i\End(S_i),&
 jU_A&=\bigoplus_i PS_i\otimes U_i .
 \end{aligned}
\end{equation}
The $S_i,T_i$ are fixed, and the subspaces $U_i\subset T_i$ vary
holomorphically, as is seen by applying matrix units. Put $a_i=\dim U_i$
and $m_i=\dim PS_i$. Then $\sum_i m_i a_i=g$.

Extend $\dagger$ complex linearly for bilinear pairings. It pairs the
simple factors by an involution $i\mapsto i^*$. Between the indicated
summands $Q_C$ has the form
\begin{equation}\label{eq:pair}
                      B_i\otimes q_i
        \quad\text{on }(S_i\otimes T_i)\times(S_{i^*}\otimes T_{i^*}).
\end{equation}
All other pairings vanish. Indeed, the dual of $S_i$ made a left
module by $\dagger$ is $S_{i^*}$. Schur's lemma gives a one-dimensional
space of compatible pairings on the simple factors, leaving a pairing
on the multiplicity spaces. Both pairings are perfect. In particular
$B_i$ is $G$-invariant. Since $P$ is self-adjoint, $B_i$ pairs $PS_i$
perfectly with $PS_{i^*}$, whence $m_i=m_{i^*}$. For $i=i^*$ the form
$B_i$ is symmetric or alternating. In the latter case a nonzero $m_i$
is at least two.

For each orbit with $m_i>0$ one need only recover the forms
\begin{equation}\label{eq:blockform}
             L_{i,\xi}(u,w)=q_i(\partial_\xi u,w),
             \qquad u\in U_i,\quad w\in U_{i^*}.
\end{equation}
Indeed \eqref{eq:pair} gives the restricted period form by multiplying
these forms by the fixed $B_i|_{PS_i\times PS_{i^*}}$. The reverse
order is determined by symmetry. Orbits with $a_i a_{i^*}=0$ contribute
nothing. The argument has required no action of $G$ on $A$.

\subsection{Recovering a block from a single pair}
Choose any irreducible $G$-submodule $\tau\subset S_i$. The perfect
pairing and complete reducibility provide a copy of $\tau^\vee$ in
$S_{i^*}$ paired perfectly with it. Choose vectors $x,y$ in these
copies with $B_i(x,y)=1$. On $B$ consider
\[
  \cE=\Hom_G(\tau,q_*\omega_C),\qquad
  \cF=\Hom_G(\tau^\vee,q_*\omega_C).
\]
They are locally free direct summands of the corresponding bundles
of homomorphisms. Each has rank $\dim\tau$ by the regular representation
over the unramified locus. The inclusions of the two copies give
\[
 U_i\hookrightarrow H^0(B,\cE),\quad
 u\longmapsto (z\mapsto z\otimes u),\qquad
 U_{i^*}\hookrightarrow H^0(B,\cF)
\]
using \eqref{eq:blocks}. On $\PP^1$ take $E,F$ to be the images
generated by these spaces in $p_*\cE,p_*\cF$. Their ranks $r,s$ are
at most $e\dim\tau$. Evaluate at $x,y$, multiply the resulting
differentials, and apply $\ell_\xi$. This defines a functional on
$H^0(E\otimes F)$, via the natural product of finite direct images.
Its restriction is precisely \eqref{eq:blockform}.

If $L_{i,\xi}(u,U_{i^*})=0$, the period pairing of $x\otimes u$ with
\emph{every} element of $U_C$ vanishes. Indeed the only possible
contributions are
$B_i(x,y')L_{i,\xi}(u,w')$ for $y'\in S_{i^*}$ and $w'\in U_{i^*}$.
This includes evaluation at $y$ of any global section of $F$. The
other condition in Lemma~\ref{lem:products} follows by symmetry of the
full period form. This verifies both conditions even when $\tau$ is
not self-dual.

\begin{proof}[Proof of Theorem~\ref{thm:gal}]
Write $d=e d(G)$. For a fixed index of the involution with $B_i$
symmetric, $L_{i,\xi}$ is symmetric and Lemma~\ref{lem:products} gives
the bound $F_d(a_i)$. For a pair of distinct indices put
$a=a_i,b=a_{i^*}$. The bound is
\[
                rb+sa-rs\leq F_d(a+b).
\]
Indeed if $a\leq d$, the left side is at most $ab$, and the last $b$
increments of $F_d(a+b)$ are at least $a$. The case $b\leq d$ is
identical. If $a,b>d$, the maximum is $d(a+b)-d^2$, which is at most
$F_d(a+b)$. For a fixed index with $B_i$ alternating use the same
estimate with $a=b=a_i$, since $m_i\geq2$. Thus the cost of each orbit
is bounded by $F_d$ of its contribution to $g$. Superadditivity and
Section~\ref{sub:spread} finish the proof.
\end{proof}

\subsection{Sharpness and extra endomorphisms}

\begin{proof}[Proof of Theorem~\ref{thm:abel}]
For an abelian group and $B=\PP^1$ we have $e=d(G)=1$ and
$F_1(g)=2g-1$. In the principally polarized space the hyperelliptic
Jacobians give equality. Indeed their $2g+2$ branch points modulo
projectivities give $2g-1$ parameters, retained by Torelli. In genus one
use the double cover given by the quotient by inversion.

For type $\delta=(d_1|\cdots|d_g)$, take a principally polarized
Jacobian $X=V/\Lambda$ as above and a symplectic basis $e_i,f_i$.
The lattice generated by $d_i e_i,f_i$ gives an isogeny $\pi:A\to X$
whose pullback polarization has type $\delta$. Multiplication by $d_g$
on $V$ gives an isogeny in the other direction. This construction is
algebraic after adding finite level, since $A$ is obtained as a quotient
of $X$ by a subgroup of $X[d_g]$. For fixed polarized $A$ there are
only finitely many kernels for $\pi$, all contained in the kernel of
the polarization, and the descended polarization is unique for each
quotient. The image therefore retains dimension $2g-1$. A complex
variety of this dimension cannot be covered by countably many smaller
closed subvarieties.
\end{proof}

\begin{corollary}\label{cor:extra}
In Theorem~\ref{thm:abel} the points with $\End^0(A)\ne\Q$ have
dimension at most $2g-2$. For simple quotients with
$\End^0(A)$ an imaginary quadratic field acting with multiplicities
$a,b$ on $U_A$, where $a,b>0$, the bound improves to $a+b-1=g-1$.
\end{corollary}
\begin{proof}
Mark an extra endomorphism, extended by zero on the orthogonal
complement, and include it and its adjoint in $R$. The two indices
$i,i^*$ in \eqref{eq:pair} are exchanged by complex conjugation.
Indeed, each primitive central idempotent is normal for the Hodge metric
and idempotent, hence Hermitian self-adjoint. Its Hermitian adjoint is
its conjugate followed by $\dagger$. Thus $a_i+a_{i^*}=\dim T_i$,
using $H_{C,\C}=U_C\oplus\overline{U_C}$.

Equality $2g-1$ in the abelian estimate requires a single orbit with
$m_i>0$, since $F_1$ is strictly superadditive on positive arguments.
A pair of distinct indices contributes at most $a_i+a_{i^*}-1$ when
both multiplicities are positive, and zero otherwise. A fixed index
can give equality only for $m_i=1$. Consequently equality forces
$PR_\C P=\C P$, impossible with the marked endomorphism.
For the last assertion mark a generator of the quadratic field.
At a point with precisely this endomorphism algebra the rational
corner $PRP$ is that field, since its elements are rational Hodge
endomorphisms of $H_A$, hence come from rational endomorphisms of $A$
by the description of morphisms of complex tori on lattices.
The complex corner has two one-dimensional factors exchanged by
conjugation. The preceding paired estimate applies. For this argument
keep just strata containing such a point. The flat matrices can be
computed near that point as in Section~\ref{sub:spread}.
\end{proof}

\begin{remark}\label{rem:unitary}
In particular, on a four-dimensional family of polarized fourfolds
with an action of $\Z[\ii]$ of signature $(2,2)$, with generically
finite moduli map and very general endomorphism ring $\Z[\ii]$, the
quotients in Theorem~\ref{thm:abel} occur only on a countable union of
proper subvarieties. Indeed, the bound $3$ applies where
$\End^0=\Q(\ii)$, and the hypothesis on endomorphisms excludes
the remaining points outside a countable union of proper subvarieties.
The unrestricted bound $7$ alone would give no information here.
\end{remark}

\begin{corollary}\label{cor:base}
Suppose the base $B$ of a $G$-cover has genus $h$. On the locus of
quotients with $\End^0(A)=\Q$ the dimension is at most
\[
                 F_d(g)+h d^2,\qquad d=\min\{g,d(G)\}.
\]
In particular a very general abelian $g$-fold admitting such a
presentation with $G$ abelian requires $h\geq (g-1)(g-2)/2$.
\end{corollary}
\begin{proof}
On a stratum containing a point with scalar endomorphism algebra,
$PRP=\Q P$ by the same Hodge argument. There is a single contributing
index with $m_i=1$, and the resulting form is symmetric. Use the two
bundles of Section~\ref{sec:gal} directly on $B$, taking their generated
image sheaves. In \eqref{eq:products} the cokernel on global sections
now has dimension at most $hrs$ by the long exact sequence. The forms
killing the selected rows come from functionals annihilating the image
in that sequence, and so cost at most $hrs$ further parameters. Since
$r,s\leq d$, the result follows.
\end{proof}

\subsection{A constraint at equality}\label{sec:equality}
The following argument describes the tangent space in the extremal
abelian case. Here a rational normal curve in $\PP(V^\vee)$ is the
image of the complete linear series of degree $\dim V-1$ on $\PP^1$.

\begin{proposition}\label{prop:equality}
Suppose that a family in Theorem~\ref{thm:abel} has moduli image of
dimension $2g-1$, with $g\geq2$. At a general point of full rank its
space of period forms on $V=U_A$, computed with $j^*Q_C$, is the span
of $\lambda^2$ for $[\lambda]$ on a rational normal curve in
$\PP(V^\vee)$.
\end{proposition}
\begin{proof}
The equality argument in Corollary~\ref{cor:extra}, now with the
original $R$, gives one fixed index with $m_i=1$. The two paired
linear series on $\PP^1$ in Section~\ref{sec:gal} are injections of
the same $V$ into the sections of generated line bundles $E,F$.
Up to a fixed scalar their products recover the symmetric space
$\mathcal L$ of period forms. Let $\phi,\psi:\PP^1\to\PP(V^\vee)$ be
the two evaluation maps.

For each $0\ne u\in V$ some nonzero form in $\mathcal L$ kills the
row $u$, since $2g-1>g$. The two sections associated to $u$ must
have a common zero. Otherwise \eqref{eq:products} and the two
vanishing implications would kill that entire form. This forces $\phi=\psi$. If the maps differed, away from finitely many points a common zero
would impose two independent conditions on $u$, and at each exceptional
point it would still impose one. The incidence would not dominate $V$.
Identifying both bundles with the pullback of $\OO(1)$ we may now
use a single series.

Let $\Gamma$ be its image. In $V\times V$ the closed locus of pairs
$u,v$ annihilated in both rows by some nonzero form of $\mathcal L$
is contained in the incidence image
\[
 R_\Gamma=\{(u,v):\lambda(u)=\lambda(v)=0
                         \text{ for some }[\lambda]\in\Gamma\}.
\]
For nonzero sections this follows as above. If one section is zero,
the other has a zero since our line bundle has at least two independent
sections and hence positive degree. The incidence image is
irreducible of dimension at most $2g-1$. For fixed $u\ne0$ choose $v$
with no common zero. Evaluation on the two rows is then an isomorphism
onto the space of compatible rows, of dimension $2g-1$.
Thus the space killing $u$ has dimension $g-1$, and the determinant
of evaluation on $v$ from this space to $(V/\C u)^\vee$ is a nonzero
homogeneous polynomial of degree $g-1$ in $v$. The closed locus
therefore has dimension $2g-1$ and equals $R_\Gamma$.
For general $u$ its fiber is the union of $\deg\Gamma$ distinct
hyperplanes. Hence $\deg\Gamma\leq g-1$. The normalization of $\Gamma$
is rational and carries $g$ independent sections, so equality holds
and the series on the normalization is complete.
Finally every quadratic relation on $\Gamma$ vanishes under
multiplication of the two series. Their products span a space of
dimension $2g-1$ by the complete series on the normalization. Its dual
is spanned by evaluations, as asserted.
\end{proof}

\subsection{Finite quotients and function fields}

\begin{corollary}\label{cor:quot}
For very general $A$ in $\Mod$, every nonconstant map from a curve $B$
to $A^m/G$, with $G$ any finite group of automorphisms, satisfies
\[
                       d(G)\gon(B)\geq g-1 .
\]
In particular no such quotient by an abelian group contains a rational
curve if $g\geq3$.
\end{corollary}
\begin{proof}
Pull back $A^m\to A^m/G$ and normalize a reduced component dominating
$B$. The resulting $C\to B$ is Galois with group a subquotient $H$
of $G$. Indeed, on the reduced geometric generic fiber the action of
$G$ is transitive and commutes with the absolute Galois group of
$\C(B)$. The stabilizer in $G$ of one Galois orbit acts transitively
on that orbit. Modulo its kernel it acts freely, since a permutation
commuting with a transitive group and fixing one point fixes them all.
These automorphisms are defined over $\C(B)$ and their number equals
the degree. This also covers curves contained in the branch image.
By induction of representations and Frobenius reciprocity,
$d(H)\leq d(G)$. A nonconstant coordinate of $C\to A^m$ gives a
quotient by simplicity. Theorem~\ref{thm:gal} excludes $e d(H)<g-1$
for $e=\gon(B)$, simultaneously for all $H,e$.
\end{proof}

\begin{corollary}\label{cor:const}
For a very general complex abelian $g$-fold $A$, $g\geq3$, and every
$l\geq1$,
\[
             A\big(\C(t_1,\ldots,t_l)^{\ab}\big)=A(\C).
\]
Here and below the superscript $\ab$ denotes the maximal abelian
extension.
\end{corollary}
\begin{proof}
A nonconstant point would give a nonconstant map to $A$ on a finite
\'etale abelian Galois cover of an open subset of affine space.
Choose a tangent vector on which its differential is nonzero and
restrict to the affine line in the corresponding direction downstairs.
The component through the chosen point is an abelian Galois cover of
an open subset of that line, by the action of its stabilizer. Completing
the curves and extending the map by properness contradicts
Theorem~\ref{thm:abel}.
\end{proof}

\section{The contribution of characters of order greater than two}
\label{sec:odd}

Let $G$ be abelian and $C/G=\PP^1$. Write $G^2$ for the subgroup
of squares and put
\[
    e_{>2}=1-\frac{1}{|G^2|}\sum_{\gamma\in G^2}\gamma,\qquad
    J_{>2}=\im\big(|G^2|e_{>2}:J(C)\to J(C)\big).
\]
A character is trivial on $G^2$ precisely when it has order at most
two. The trivial character does not occur on $H_C$.
For a quotient $f:J(C)\to A$ let $b=\dim f(J_{>2})$.

\begin{theorem}\label{thm:strata}
For each $0\leq b\leq g$ the exact dimension bound in $\Mod$ for
quotients with this value of $b$ is
\[
           b+F_1(g-b)=
           \begin{cases}
            2g-b-1 &\text{if }b<g,\\
            g       &\text{if }b=g.
           \end{cases}
\]
Each bound is attained by a cyclic group of order at most six.
For $b=g$ one can use order three, even with simple quotients.
\end{theorem}

If $G$ has odd order then $G^2=G$ and $H_C^G=0$, so $b=g$.
This gives Theorem~\ref{thm:odd} from Theorem~\ref{thm:strata}.
In particular a very general abelian surface admits no nonconstant
map from an abelian cover of $\PP^1$ of odd order.

The key point is that the coincidence of two linear series, already
forced by more than $a$ tangent directions on a symmetric block of
size $a$, yields a meromorphic function on the covering curve.
When the characters are distinct, this function controls the poles
of a lift of a tangent vector.

\begin{lemma}\label{lem:ratio}
In the decomposition \eqref{eq:blocks} suppose $i=i^*$, $B_i$ is
symmetric, and $S_i$ contains a character $\chi$ with $\chi^2\ne1$.
For $B=\PP^1$ the space of forms \eqref{eq:blockform} has dimension
at most $a_i$.
\end{lemma}
\begin{proof}
Write $U=U_i$ and $a=\dim U$. Choose $\chi,\chi^{-1}$ vectors
$x,y\in S_i$ paired to one. Denote the two flat embeddings of $T_i$
by $j_+(v)=x\otimes v$ and $j_-(v)=y\otimes v$.
Suppose the dimension exceeds $a$, necessarily with $a\geq2$.
This rank condition persists on a neighborhood. At every point
of that neighborhood and for every $0\ne u\in U$ some nonzero block
form kills the row $u$. The proof of Proposition~\ref{prop:equality}
up to the equality $\phi=\psi$ uses just this property. Thus the two
evaluation maps to $\PP(U^\vee)$ coincide, with fixed divisors removed.
On each fiber it follows that
\begin{equation}\label{eq:zeta}
                    j_+(w)=\zeta\,j_-(w)\qquad(w\in U)
\end{equation}
for a single meromorphic function $\zeta$ on $C$. Indeed at the generic
point the two evaluations on $U$ are proportional. The ratio transforms
by $\chi^2$ (or its inverse with the opposite convention), and is
therefore nonconstant.

Fix a central fiber. Let $\Sigma$ consist of the ramification points
of the meromorphic map $\zeta:C\to\PP^1$, its zeros and poles, and the
base points on $C$ of both linear series of differentials. Choose $u\in U$ so that
$j_+(u)$ has the minimum vanishing order of $j_+(U)$ at every point
of $\Sigma$. This avoids only finitely many proper linear subspaces.
Choose a tangent $\xi$ giving a nonzero block form which kills $u$,
and take a disc in that direction with coordinate $t$ centered at zero.
By \eqref{eq:pair} the period derivative of $x\otimes u$ pairs to
zero with every element of $U_C$. Thus the derivative of $u$ modulo
$U$ in $T_i$ is zero. We can choose a holomorphic extension $u_t$
in the varying $U_i$ with derivative zero in flat coordinates, by
subtracting a suitable first-order term in the Hodge bundle.

Both relative differentials $j_\pm(u_t)$ now have all periods
stationary to first order. Locally write them as $a_\pm(t,z)\,dz$
in fiber coordinates. They admit absolute lifts along the central
fiber of the form
\[
        a_\pm(0,z)\,dz+b_\pm(z)\,dt,\qquad
        \partial_z b_\pm=\partial_t a_\pm(0,z).
\]
To see this, take local branches of the fiber integrals from a common
local section. Two branches differ by a period, whose derivative at
zero vanishes. Their total differentials therefore glue along the
central fiber. Project the lifts onto the indicated characters by
averaging. The differential identities persist, since the averages
can be taken on the local primitives before differentiating.

The wedge of the two lifts is invariant under $G$. It is a section
of $\omega_C\,dt$ and $H^0(C,\omega_C)^G=0$. Hence on the central
fiber
\[
                       v=\frac{b_+}{a_+}=\frac{b_-}{a_-}
\]
as meromorphic coefficients in this chart. The vector
$\partial_t-v\partial_z$ is independent of the chart since it is the
unique meromorphic lift of $\partial_t$ killed by the first absolute
form. Off $\Sigma$ the ratio in \eqref{eq:zeta} is holomorphic in
the family near the point in question. In fact use any local section
$w_t$ whose minus differential is nonzero there to form the ratio
on nearby fibers. Differentiating $a_+=\zeta a_-$ and using the
identities for $b_\pm$ gives
\[
          \partial_t\zeta=
          \frac{\partial_z b_+-\zeta\,\partial_z b_-}{a_-}
               =v\,\partial_z\zeta
                 \quad\text{at }t=0 .
\]
This meromorphic identity shows $v$ is regular off $\Sigma$ because
$\partial_z\zeta$ is nonzero there. At every point of $\Sigma$ the
coefficient $v$ has pole order at most the vanishing order of $a_+$,
which was chosen minimal.

Consequently for \emph{every} $w\in U$ with $j_+(w)=a_w\,dz$ the
local expressions $a_w(dz+v\,dt)$ are regular. They glue since they
are the product of the absolute lift of $j_+(u)$ with the global meromorphic function
$j_+(w)/j_+(u)$. By \eqref{eq:KS} this makes the period derivative zero on all
of $j_+(U)$. Pairing with $j_-(U)$ contradicts the choice of $\xi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strata}]
Let $I$ consist of the indices in \eqref{eq:blocks} for which $S_i$
contains a character of order greater than two. This set is stable under
$i\mapsto i^*$ by the perfect $G$-invariant pairing. Write
$h=\sum_{i\in I}m_i a_i$. The rank of $e_{>2}j$ on $U_A$ is $b$,
since it computes pullback by $f\circ (|G^2|e_{>2})$ up to a nonzero
scalar. Equivalently $2b$ is the rank on rational cohomology, constant
on every connected stratum. The projector vanishes on the summands
outside $I$, so $b\leq h$. We do not need $P$ to commute with $e_{>2}$.

Inside $I$ consider only the orbits with $m_i>0$. A fixed index with
symmetric $B_i$ contributes at most $a_i$ by Lemma~\ref{lem:ratio}.
For alternating $B_i$ the contribution is at most $2a_i-1$ if $a_i>0$,
and $m_i\geq2$. A pair of distinct indices contributes at most
$a_i+a_{i^*}-1$ when both are positive, and zero otherwise. Thus the
total from $I$ is at most $h$. The argument of Theorem~\ref{thm:gal}
bounds the remaining contribution by $F_1(g-h)$. Since each increment
of $F_1$ is at least one, we obtain
\[
                 h+F_1(g-h)\leq b+F_1(g-b).
\]

\smallskip
\noindent\emph{Sharpness for cyclic cubic covers.}
For $b\geq1$ take the smooth complete model $C$ of
\begin{equation}\label{eq:cubic}
             u^3=\prod_{j=1}^{b+1}\frac{x-a_j}{x+a_j},
           \qquad a_j\ne0,\quad a_i^2\ne a_j^2\ (i\ne j).
\end{equation}
The cubic cover has genus $2b$. With $\rho(u)=\exp(2\pi\ii/3)u$
fixing $x$ and $\sigma(x,u)=(-x,u^{-1})$ we have a dihedral action.
The reflection $\sigma$ fixes precisely two points, one above each
of $0,\infty$. Thus $D=C/\langle\sigma\rangle$ has genus $b$.
The invariant differentials for $\sigma$ and $\rho\sigma$ have zero
intersection, since the full quotient has coordinate $x^2$. These
two $b$-dimensional spaces are complementary, and the reflections
are conjugate. Hence $J(C)\sim J(D)^2$ and $J(D)$ is a quotient.

The curves $C$ vary in dimension $b$. Indeed for fixed $C$ there
are finitely many choices of the two automorphisms, and the remaining
coordinate changes on the line preserving the induced involution are
$x\mapsto cx$ and $x\mapsto c/x$. Labels and signs are finite choices.
Thus there is precisely one continuous coordinate freedom among the
$b+1$ parameters. A fixed $J(D)$ permits only countably many polarized
$J(C)$ by the isogeny, hence only countably many $C$ by Torelli.
The moduli of $J(D)$ therefore have dimension $b$.

For $0<b<g$ combine \eqref{eq:cubic} with an independently varying
hyperelliptic double cover of genus $g-b$, moving its branch points
off the cubic branch set. The normalized fiber product is a connected
cyclic cover of order six. The maps to $J(D)$ and to the hyperelliptic
Jacobian give a joint surjection, since their differential spaces have
disjoint character supports of orders three and two. The value of
the invariant is $b$. The products have dimension $b+2(g-b)-1$ in
moduli, since a fixed product admits at most countably many polarized
factor decompositions. For $b=0$ just use the double cover.
The change of polarization type in Section~\ref{sec:gal} preserves
$b$ and the image dimension. The simplicity assertion follows from
Proposition~\ref{prop:cubic} below.
\end{proof}

\begin{proposition}\label{prop:cubic}
For the family \eqref{eq:cubic} the monodromy on $H_1(D,\Q)$ is
Zariski dense in its symplectic group, and the very general $J(D)$
has endomorphism ring $\Z$. Thus the cubic bound is sharp even for simple quotients with
no extra endomorphisms, in every polarization type.
\end{proposition}
\begin{proof}
We describe the monodromy on $H_1(D,\Q)$ as the ordered $a_j$ vary.
The map $D\to\PP^1_z$, $z=x^2$, has degree three. Its monodromy
group is $S_3$ in the action on the cosets of a reflection. It has
simple branching at $0,\infty$ and total branching at the
$n=b+1$ points $t_j=a_j^2$.

For any embedded arc from $0$ to $t_j$ avoiding the other branch
points, its two lifts leaving the ramification point over zero form
a closed curve with class $\alpha$ up to sign. The preimage of a
small closed disc neighborhood of the arc is an annulus. Indeed it
is connected, has Euler characteristic $3-1-2=0$, and has two
boundary circles, of degrees one and two, since the boundary
permutation is a transposition. It retracts onto the lifted arc
graph, with the closed curve as its core.

Move $t_j$ twice around $0$ in that disc. The motion lifts to a loop
in the $a$-parameters since the winding number is even. Use disc
coordinates centered at zero, rotate an inner disc twice and taper
the rotation to zero across a boundary collar. The final map is the
square of the boundary Dehn twist. On the two preimage collars it lifts
to twists of powers two and one, of the same sign, since the angular
coordinate upstairs divides the change of angle by the covering degree.
Extend by the identity elsewhere. This is
the monodromy up to isotopy. In fact transporting a cover along the
motion is determined on the punctured sphere by path lifting, and
extends over the ramification points. Two final lifts could differ
only by a deck transformation, and the centralizer of $S_3$ on three
letters is trivial. Both twists are about the annulus core. Each
oriented crossing gains the corresponding number of copies of that
core, so the action on homology is
\[
              v\longmapsto v\ \pm\ 3(v\cdot\alpha)\alpha .
\]

We check that one obtains a spanning set of classes with connected
intersection graph. Choose disjoint arcs except at their common
endpoint $0$, arranged in cyclic order with distinct tangent rays.
Their union is a tree. Its inverse image has vertices $s,r$ over zero
(the ramified and ordinary point), and $P_j$ over $t_j$. Write
$e_j,f_j:s\to P_j$ and $h_j:r\to P_j$ for its three edges over
the $j$-th arc. The graph surjects on first homology of $D$. Indeed
the inverse image of a regular neighborhood retracts onto the graph
by the vertex discs and edge bands, and the remaining disc downstairs
contains just the simple branch value $\infty$, so contributes two
discs upstairs. The classes $\alpha_j=e_j-f_j$ intersect one another
once up to sign, since two distinct lifted cores cross transversally
at $s$ in the local square-root coordinate and nowhere else.

Modulo the $\alpha_j$ the cycles of the graph are spanned by
$(e_j-h_j)-(e_{j+1}-h_{j+1})$ for $1\leq j<n$. These differences are
also obtained, up to sign, from arcs. To reach $t_j$ first follow the
side of the adjacent ray to $t_{j+1}$ facing away from $t_j$. Go around
that endpoint once and return on the side facing $t_j$, then turn
through the empty sector to $t_j$ without revisiting zero. Take the detour narrow so that
this is a simple arc disjoint from the other rays away from zero.
On retracting the two lifts to the graph, the outgoing difference on
the detour is zero modulo $\alpha_{j+1}$. The three-cycle around
$t_{j+1}$ sends the two sheets from $s$ to a pair containing the
sheet from $r$. The turn near zero preserves this ordinary sheet,
though it may exchange the two ramified sheets. The return contributes
$\pm(e_{j+1}-h_{j+1})$ and the final leg contributes the opposite
sign times $e_j-h_j$. This proves the spanning assertion. For $n\geq3$
each detour core intersects the core of a third ray once at $s$.
For $n=2$ the first two classes already span the homology of the
genus one curve. This proves connectedness.

Put $V_D=H_1(D,\Q)$. In the identification
$\mathfrak{sp}(V_D)=\Sym^2 V_D$ the Lie algebra of the Zariski closure
contains $\alpha^2$ for each of the indicated classes, since the
powers of the transvection are dense in its additive one-parameter
group. The bracket of $\alpha^2$ with $\beta^2$ gives a nonzero
multiple of $\alpha\beta$ on every edge of the intersection graph.
Along a shortest path from $\alpha$ to $\beta$ of length at least
two, let $\gamma$ be the penultimate vertex. By induction the Lie
algebra contains $\alpha\gamma$. Its bracket with $\beta^2$ is a
nonzero multiple of $\alpha\beta$, since $\alpha\cdot\beta=0$ and
$\gamma\cdot\beta\ne0$. The classes span, so the Lie algebra is all
of $\mathfrak{sp}(V_D)$. The symplectic group is connected, proving
density.

Any finite index subgroup of the monodromy contains a positive power
of each of these transvections. An operator commuting with those powers
preserves every indicated line, by taking the image of the transvection
minus the identity. Its scalars on intersecting lines coincide by the
transvection formula. It is therefore scalar on the entire homology.
An extra endomorphism at a very general point would occur on a
dominating graph stratum and hence, by taking a closed point over the
function field, over a finite cover of a nonempty open of the parameter
space. Its action on homology would commute with a finite index subgroup,
since deleting a proper algebraic subset of a smooth connected complex
variety induces a surjection on fundamental groups. This is impossible.
The isogenies used to change the polarization preserve the rational
endomorphism algebra $\Q$, whose only order is $\Z$.
\end{proof}

\begin{corollary}\label{cor:simple}
For simple quotients, any nonzero contribution from a character of
order greater than two gives the bound $g$. For $g\geq2$, every irreducible family
of quotients attaining $2g-1$ has at a very general point a presentation
as a quotient of a hyperelliptic Jacobian.
\end{corollary}
\begin{proof}
If $f(J_{>2})$ is nonzero then it equals $A$ by simplicity. At maximal dimension a very
general point is simple by Corollary~\ref{cor:extra} and has $b=0$.
Some quadratic character must contribute. The corresponding double
quotient $C/\ker\chi\to\PP^1$ has Jacobian mapping nontrivially to
$A$ via pullback to $J(C)$, hence surjectively.
\end{proof}

\section{Rational equivalence in a family}\label{sec:trace}

We give the trace argument in detail. It is the relative version of
Mumford's method \cite{Mu,AP}. Compare the use of absolute forms along
a fiber in \cite[Section 3]{CNP}. The trace of a global absolute form
works in every positive degree. For forms given only along one fiber
we need degree two. We construct their traces using local extensions.

\subsection{Witnesses for rational equivalence}
For two effective cycles $z,z'$ of degree $n$ on a projective variety
$X$, equality in $\CH_0(X)_\Q$ is equivalent to the existence of an
integer $l>0$, an effective cycle $b$ of some degree $k$, and a map
\begin{equation}\label{eq:path}
 H:\PP^1\to\Sym^{ln+k}X,\qquad H(0)=lz+b,\quad H(\infty)=lz'+b .
\end{equation}
Indeed, express $l(z-z')$ as a sum of differences of zero and pole
fibers of rational functions on normalized curves mapping to $X$.
Add their pole fibers to form $b$ and add the moving fibers to $lz'$.
Conversely the moving points of a rational curve in a symmetric power
give rationally equivalent fibers. For example, order them after a
finite cover of $\PP^1$, normalize and sum the pushforwards of the
divisor of the parameter. This gives the difference of the end cycles
multiplied by the degree of the cover.

This description works in relative symmetric powers. Enumerating
$l,k$ and the graph polynomials of $H$ makes the equivalence relation
a countable union of constructible sets. In particular an uncountable
orbit contains a dense open subset of an integral curve. For the
arguments below it suffices to work on such an open subset.

Consider a smooth family of curves $\cB\to S$ and maps
$f_1,\ldots,f_n:\cB\to\cA$ over $S$, with a reference cycle $z_0$
depending only on $S$. Suppose that on the general points of each
curve the sum of these points is rationally equivalent over $\Q$ to
$z_0$. The following precise parameter convention will be useful.
Include a marked point on the curve if the reference cycle is obtained
by evaluation. For each choice of the discrete data of
\eqref{eq:path}, the image of the witness space in $\cB$ is constructible.
The condition that its intersection with a fiber have dimension one
is constructible on $S$. These conditions suffice because, if the equivalence
holds on a dense open of a given curve, some single choice covers a
dense open there by uncountability. After stratifying as in
Section~\ref{sub:spread}, a witness space dominates the total curve on
each retained stratum. Taking a closed point over its function field
and shrinking gives a witness over a finite \'etale cover of a dense
open of $\cB$. We can use it locally there. In the argument with a
fixed abelian variety, the same construction applies with $\cA=X\times S$.
The ordered points may repeat and individual maps may be constant.

\begin{lemma}[Trace along the central fiber]\label{lem:trace}
Restrict the preceding family to a disc $\Delta$ through a general
$s\in S$ in any tangent direction. Set $B=\cB_s$ and $A=\cA_s$.
For $\eta\in H^0(A,\Omega^2_{\cA_\Delta}|_A)$ one has
\begin{equation}\label{eq:trace}
            \sum_{j=1}^n f_j^*\eta=0
          \quad\text{in }H^0(B,\Omega^2_{\cB_\Delta}|_B).
\end{equation}
For fixed $X$, a global two-form $\eta$ on $X$ satisfies on the total
parameter space $\cB$ the identity
$\sum_j f_j^*\eta=\operatorname{Tr}_{z_0}\eta$, where the right side
is pulled back from $S$.
\end{lemma}
\begin{proof}
We recall the construction of the trace. For a holomorphic family of
effective cycles on a smooth source $Y$, locally order the points after
a finite cover and sum the pullbacks of the form. Over a dense open the
sum descends since it is invariant under reorderings. It extends across
codimension one. Its pullback to the normalization of an ordering cover is regular,
and a pole downstairs would still give a pole upstairs. In coordinates
at a general point of a branch divisor the normal parameter changes by
$t=u^e$. Even a simple pole multiplying $dt$ retains a pole, and terms
without $dt$ retain theirs separately. Equivalently the descended
meromorphic form is obtained by the field trace divided by the degree.
The remaining extension on the smooth source follows across codimension
at least two. This construction uses a dominating component of the
ordering cover with its reduced structure, so generic multiplicities
are counted.

The trace commutes with pullback along maps of smooth sources, including a
map into a diagonal or a branch locus. Indeed on a resolution of the
ordering cover the equality between the pulled back trace and the
ordered sum holds everywhere, since it holds on a dense open. After
base change to the new source take a resolution of a component
dominating it. There the equality still holds, and pullback by a
dominant map of smooth complex varieties detects differential forms.

For a form given only along $A$, take disjoint neighborhoods of the
finitely many support points of a cycle and extend the form locally
in each. Near that cycle one can sum the traces for these neighborhoods.
Two extensions on a common chart differ by the disc parameter times a
regular form. The same is true after taking the trace, since the maps
are over the disc. This defines a trace in the restriction of the
\emph{absolute} cotangent exterior power to the central fiber, with the
preceding compatibility.

Apply this to \eqref{eq:path} on the open set with witnesses. For the
product of the witness source with $\PP^1$, every such two-form along
the central fiber is pulled back from the source because $H^0(\PP^1,\Omega^1)=0$
and regular functions on $\PP^1$ are constant. Its two endpoint
restrictions agree. The auxiliary cycle cancels, and we divide by $l$.
The trace of $z_0$ factors through the disc and is zero in degree two.
Shrink $S$ so that the common open set with witnesses is dense on
each curve. The cover remains \'etale after pullback to any of our discs,
so it detects absolute forms along the central fiber, including terms
involving $dt$. This proves \eqref{eq:trace} on a dense open of $B$,
hence on all of $B$. For fixed $X$ use the global form on the whole witness space
and retain the term from the reference cycle.
\end{proof}

\section{The rank of an orbit curve}\label{sec:rank}

Let $f=(f_1,\ldots,f_n):B\to A^n$ be nonconstant, and suppose $c_n f$
is constant on a dense open. Call the tuple \emph{generating} if the
sum of the images of the homomorphisms $J(B)\to A$ induced by the
$f_j$ is $A$. Define
\begin{equation}\label{eq:E}
 V=H^0(A,\Omega^1_A),\qquad
 E=\im\big(V\otimes\OO_B\longrightarrow\omega_B^{\oplus n}\big),
 \qquad v\longmapsto s_v=(f_j^*v)_j .
\end{equation}
At a general $b\in B$, with a nonzero tangent vector, $r=\rk E$ is
the dimension spanned in $T_0A$ by the $n$ velocity vectors, translated
to zero. Their sum is zero. Indeed the sum map is constant on the
curve, since after multiplication by $l$ in \eqref{eq:path} it is
constant on a dense open, and multiplication by $l$ is finite.
In particular $r\leq n-1$.

\begin{theorem}\label{thm:rank}
The locus of $A$ admitting a generating tuple as above with rank at
most $r$ has dimension at most $F_r(g)$ for $r\geq1$. In particular
on a very general $A$ every nonconstant ordered orbit curve has
velocity span of dimension at least $g-1$ at its general point.
\end{theorem}
\begin{proof}
In the families of Section~\ref{sec:trace} generation is surjectivity
of the sum map $J(B)^n\to A$. Rank is stratified by the minors of
\eqref{eq:E}, imposing vanishing identically on a fiber by testing
whether the open nonvanishing locus meets it. We work on one such
stratum at a general point and use $r$ for the actual rank. Assume
$r<g$ and choose a general $(r+1)$-plane $W\subset V$ generating $E$.

Suppose $P_{A,\xi}(W,V)=0$. Thus $D_{A,\xi}W=0$. By \eqref{eq:KS}
we can lift each $w\in W$, linearly in $w$, to an absolute one-form
$\widetilde w$ along $A$ over the disc in direction $\xi$. Denote the
tuple of pullbacks by $\widetilde s_w$. Lemma~\ref{lem:trace} applied
to $\widetilde w\wedge\widetilde w'$ gives
\begin{equation}\label{eq:isotropic}
          \sum_{j=1}^n \widetilde s_{w,j}\wedge
                         \widetilde s_{w',j}=0
                         \qquad(w,w'\in W).
\end{equation}

Take arbitrary $v\in V$. Locally on $B$ write $s_v$ as a regular
linear combination of the $s_w$ for a basis of $W$, and use the same
coefficients on $\widetilde s_w$. The differences of these local lifts
on overlaps are $c_{\alpha\beta}\,dt$, with
$c_{\alpha\beta}\in\OO_B^{\oplus n}$ representing the connecting class
of $s_v$. Pairing each lift with $\widetilde s_{w'}$ in
\eqref{eq:isotropic} and subtracting gives
\[
                   \sum_j c_{\alpha\beta,j} s_{w',j}=0 .
\]
Because $W$ generates $E$, the same identity holds with any $s_{v'}$
in place of $s_{w'}$. Serre duality now gives
\begin{equation}\label{eq:sum}
           \sum_{j=1}^n P_{B,\xi}(f_j^*v,f_j^*v')=0
                          \qquad(v,v'\in V).
\end{equation}
This computation uses the image sheaf, so no nondegeneracy of the
pointwise dot product on $E$ is needed.

The flat map $H_A\to H_B^{\oplus n}$ with components $f_j^*$ is
injective by generation. The left side of \eqref{eq:sum} computes
the period form for its induced polarization. Hence $D_{A,\xi}=0$.
It follows that restriction to $W\times V$ detects the entire space of
period forms. Lemma~\ref{lem:rows} and the passage to closures give the
bound. On a simple $A$ generation follows from nonconstancy.
Since $F_r(g)<N_g$ for $r\leq g-2$, the last statement follows,
simultaneously for all $n$.
\end{proof}

\begin{corollary}\label{cor:any}
For $g,n\geq2$, the locus in $\Mod$ on which some degree $n$ orbit is
uncountable has codimension at least
\[
            \min\left\{g-1,\binom{\max\{g-n+1,0\}}2\right\}.
\]
When the minimum is $g-1$ the estimate is sharp.
\end{corollary}
\begin{proof}
On simple varieties use Theorem~\ref{thm:rank}. The nonsimple locus
has dimension at most $\max_{1\leq a<g}(N_a+N_{g-a})=N_g-(g-1)$.
Indeed, by Poincar\'e reducibility it is covered by countably many
isogeny families from products. The choices of isogeny kernel and
polarization on each fixed product give at most countably many points,
since finite subgroups and homomorphisms to the dual are countable.
The graph parameterization and the fiber dimension theorem give the
stated bound. Products of an elliptic curve and a polarized
$(g-1)$-fold give equality, using a product polarization of type
$\delta$ and the pairs $(x,-x)$ in the elliptic factor, padded with
fixed points. The product map has countable fibers by the same
countability of abelian subvarieties and polarizations.
\end{proof}

\subsection{Surfaces in an orbit}\label{sec:surfaces}
One can save a further row of the period form if the orbit contains
a surface. We give the argument for simple targets.

\begin{proposition}\label{prop:surface}
Let $n\geq3$. Among simple $A$ in $\Mod$, the locus admitting an orbit
of degree $n$ and dimension at least two has dimension at most
$F_{n-2}(g)$. In particular on a very general $A$ any orbit containing
a surface has degree at least $g+1$.
\end{proposition}
\begin{proof}
Take a smooth projective model $Y$ of an integral surface in the orbit,
with maps $f_j:Y\to A$ whose product has rank two at a general point.
Choose a general smooth very ample curve $B\subset Y$ on which the
tuple is nonconstant. Use countably many families as before, including
$Y,B$ and the maps, and put the rational equivalence witnesses on
a dense open of $Y$. The proof of Lemma~\ref{lem:trace} works verbatim
with the family of surfaces in place of the family of curves. On
strata containing a simple target the maps on $B$ jointly generate it
at that point and thus generically, by the rank on homology. We impose this condition when parameterizing the data. We also require
$B$ to meet both the rank-two locus of the tuple on $Y$ and the open
set with witnesses. These are constructible requirements and hold for
the general choice of $B$ above.

Set $m=n-1$, $V=U_A$, and
$T_0=\{(z_1,\ldots,z_n)\in\C^n:\sum z_j=0\}$ with its nondegenerate
bilinear dot product. If the rank in \eqref{eq:E} along $B$ is less
than $m$, Theorem~\ref{thm:rank} suffices. Otherwise, at a general $x\in B$ and for $b\in T_xY$ write
\[
       M_b:V\to T_0,\qquad
       M_b(v)=\big((f_j^*v)_x(b)\big)_j .
\]
For $0\ne a\in T_xB$, $M_a$ is onto. The trace of invariant
two-forms on $Y$ gives
$\langle M_a v,M_b w\rangle=\langle M_a w,M_b v\rangle$.
Thus $\ker M_a\subset\ker M_b$, and $M_b=S_b M_a$ for an endomorphism
$S_b$ of $T_0$. If $b$ is independent of $a$, $S_b$ is nonscalar
because the tuple has rank two. This also rules out an orbit surface
for $n=2$, when $m=1$ (the rank along $B$ must then be one).

Degree one is excluded by the sum map modulo torsion. For the dimension
estimate we may now suppose $n\geq3$ and $g\geq m+1$, since otherwise
the estimate for $n\geq3$ is automatic.
Choose a general $m$-plane $W\subset V$. The map
$W\otimes\OO_B\to E$ is generically an isomorphism. It is an
isomorphism at the finitely many points outside the preceding good
open set of $B$, by generation. Throughout that open set we may further
require
\begin{equation}\label{eq:surface-span}
                       \sum_{b\in T_xY} M_b W=T_0 .
\end{equation}
Indeed, for fixed $x$ the condition $\dim M_a W\leq m-2$ has
codimension at least four if nonempty. For rank $m-1$ the image is
a hyperplane. This rank stratum has codimension one and maps onto
the space of hyperplanes with equidimensional fibers, by linear
changes of basis lifting automorphisms of $T_0$. Failure of
\eqref{eq:surface-span} requires that hyperplane to be invariant under
a nonscalar $S_b$, a further proper closed condition. Allowing $x$ to
vary on $B$ still leaves a proper exceptional set.

Suppose $D_{A,\xi} W=0$. Lift $W$ as in the proof of
Theorem~\ref{thm:rank}, now pulling the forms back to the total
surface family over a disc. Along $B$, evaluate the lifted tuples
on a local lift of $\partial_t$ tangent to the total curve family.
Write $c(w)\in T_0$ for the orthogonal projection of this tuple of
values to $T_0$. The mixed trace identity is
\begin{equation}\label{eq:mixed}
      \langle c(w),M_b w'\rangle=\langle c(w'),M_b w\rangle
               \qquad (w,w'\in W,\ b\in T_xY).
\end{equation}
We may project the lifted tuples to $T_0$ throughout, since their
relative parts already have sum zero.

For $v\in V$ there is a unique rational section $w_v$ of
$W\otimes\OO_B$ with $s_{w_v}=s_v$. Use its coefficients on the
projected lifts to lift $s_v$ meromorphically. At every possible pole
we are in the good open set. There $M_b w_v=M_b v$ for all $b$ as
a meromorphic identity, by $\ker M_a\subset\ker M_b$. Thus
\[
            \langle c(w_v),M_b w\rangle=\langle c(w),M_b v\rangle .
\]
The right side is regular for regular local $b$ and $w$. By
\eqref{eq:surface-span} the vectors $M_bw$ include a local frame,
so $c(w_v)$ is regular by nondegeneracy of the dot product on $T_0$.
In a local tangent frame of the total curve family along $B$ consisting
of $a$ and the chosen lift of $\partial_t$, the two values are
$s_v(a)$ and $c(w_v)$. Both are regular. This removes every pole of
the lift in $(\Omega^1_{\cB_\Delta}|_B)^{\oplus n}$. Consequently all $s_v$ have global
lifts along $B$, giving $D_{A,\xi}=0$ by the injection on cohomology.
Restriction to $m$ rows now gives $N_g-\binom{g-m+1}{2}=F_{n-2}(g)$.
\end{proof}

\section{Normalized orbits at the boundary}\label{sec:boundary}

\begin{proof}[Proof of Theorem~\ref{thm:orbits}]
For $X=A^m$ a nonconstant ordered curve in $X^n$ gives such a curve
in $A^n$ under at least one projection $X\to A$. Proper pushforward
preserves rational equivalence. Hence $g-1\leq r\leq n-1$ by
Theorem~\ref{thm:rank}. This proves the first assertion, by the
countable parameterization in Section~\ref{sec:trace}. For $g=1$
degree one orbits are countable by the sum map modulo torsion.
Assume henceforth that $n=g\geq2$.

\smallskip
\noindent\emph{Tuples on moving curves.}
Fix a torsion point $\tau\in X$. Let $D_\tau\subset X^g$ be the union
of the images of all nonconstant ordered curves on which the sum is
$\tau$ and the class is constant on a dense open. This enlarged set
includes special points of such curves. We prove its dimension bound
on each of the parameter spaces of Section~\ref{sec:trace}, now with
$X$ fixed and sum $\tau$. On a smooth stratum let
$f=(f_1,\ldots,f_g):\cB\to X^g$ be the universal tuple, and choose
a projection to one factor $A$ for which it varies along the general
curve. Write $f_j^a$ for the $a$-th coordinate, numbering the chosen
factor first.

At a general point of $\cB$ take a nonzero vertical tangent vector
$v$ and let $w$ be any tangent vector. In $T_0A$ put
$u_j=df_j^1(v)$ and $w_j=df_j^1(w)$ by translation. We have
\begin{equation}\label{eq:voisin}
       \sum_j u_j=\sum_j w_j=0,\qquad
       \sum_j u_j\wedge w_j=0 .
\end{equation}
The last equality follows by evaluating the fixed-target identity of
Lemma~\ref{lem:trace} on $v,w$ for all invariant two-forms from $A$.
The reference term comes from the base of the curve family.
By Theorem~\ref{thm:rank}, $H=\langle u_1,\ldots,u_g\rangle$ is a
hyperplane. If $H=\ker\lambda$, contraction gives
$\sum_j\lambda(w_j)u_j=0$. The only relation among the $u_j$ is their
sum. Thus all $\lambda(w_j)$ are equal and their sum is zero, so every
$w_j$ lies in $H$. This is the tangent calculation of
Voisin \cite[Lemma 6.4]{Vo}.

On the rank locus the hyperplane defines a morphism
$\rho:\cB^\circ\to\PP(H^0(A,\Omega^1_A))$. Shrink to a dense open
where the preceding relations hold identically. On each irreducible
component of a fiber of $\rho$ all the $f_j^1$ are constant.
Otherwise we could restrict to a curve in that component, normalize
and complete it. The resulting nonconstant map to $A$ would pull back a
fixed nonzero invariant one-form to zero, contrary to simplicity.

For a tangent $w$ along the smooth part of that component we thus have
$w_j=0$ for all $j$. Use in Lemma~\ref{lem:trace} the wedge of a form
from the first factor with a form from factor $a>1$. It gives
\[
                    \sum_j u_j\otimes df_j^a(w)=0 .
\]
The unique relation among the $u_j$ and $\sum_j df_j^a(w)=0$ force
every $df_j^a(w)$ to vanish. Hence the entire tuple is constant on
each component. The image of $(\rho,f)$ has finite fibers over the
projective space, so the closure of $f(\cB)$ has dimension at most
$g-1$. This proves the bound for $D_\tau$, including all special
points in the families.

\smallskip
\noindent\emph{All representatives.}
The sum of a tuple equivalent over $\Q$ to a normalized one is torsion.
Indeed multiplication by the integer in \eqref{eq:path} makes their
sums equal. There are only countably many possible $\tau$. Consider
the pairs $(y,z)$ with $y\in\bigcup_\tau D_\tau$, $z$ normalized and
$c_g(y)=c_g(z)$. These pairs form a countable union of constructible
sets by the preceding parameterization and \eqref{eq:path}. Their
second projections cover $M_g(X)$, since each positive-dimensional
orbit contains a moving curve on a dense open.

Stratify the pair sets into irreducible locally closed pieces. If a
piece is generically finite over its first image, its second image
has dimension at most $g-1$. Otherwise a general pair lies on a
positive-dimensional fiber over $y$. Through its second coordinate
one can take a curve in that fiber and normalize its closure.
Consequently such second coordinates belong to $D_0$. Their image
again has dimension at most $g-1$, since an irreducible constructible set
over $\C$ cannot be covered by countably many closed sets of smaller
dimension. This treats also representatives that are isolated in
their own part of the orbit.
\end{proof}

\begin{remark}
The proof gives a slightly finer distinction. The normalized
representatives in $M_g(X)$ outside $D_0$ have dimension at most
$g-2$. On each pair piece retain the locus where projection to $y$ is
quasi-finite, of dimension at most $g-1$. Any pair with $z\notin D_0$
lies in this locus, since a positive-dimensional fiber through the
pair would give a moving curve through $z$. Each such $z$ in $M_g(X)$
is paired with uncountably many $y$, so some retained piece has
positive-dimensional fiber over $z$. The assertion follows by the
fiber dimension theorem.
\end{remark}

\section{Several fixed periods and a contact form}\label{sec:contact}

We now use the variation of the points of an orbit together with
the variation of the abelian variety. The next lemma is the dimension
estimate we need. The freedom to vary a whole plane of differentials
will be essential.

\subsection{The uniformizing space}
Let $T$ be a smooth irreducible complex algebraic variety of dimension
$t$, carrying a polarized abelian scheme of relative dimension $g$.
Throughout this section assume that the very general fiber has
Mumford--Tate group $\mathrm{GSp}_{2g}$. We allow a finite level
structure and shrink the base as necessary. Choose $m\geq1$ sections
$P_i$ which are independent modulo torsion over the function field.
On a small simply connected analytic open set write $\tau$ for the
symmetric period matrix and $z_i$ for holomorphic logarithms of the
sections. In normalized coordinates $U=\C^g$ is the space of invariant
one-forms, $\tau:U\to U^\vee$, and $z_i\in U^\vee$. A change of
logarithm adds $a+\tau b$ for constant vectors. For type
$\delta$, with diagonal matrix $\Delta$ of elementary divisors,
use the lattice $\Delta\Z^g+\tau\Z^g$ in these coordinates.

We record precisely the consequence of mixed Ax--Schanuel used below.
The uniformization of the $m$-fold fiber power of the universal family is
\[
 u:\mathcal X=(U^\vee)^m\times\mathfrak H_g\longrightarrow \mathcal M.
\]
Here $\mathfrak H_g$ is Siegel space and
$\dim\mathcal M=N_g+gm$. This is a mixed Shimura variety of Kuga
type for $V^m\rtimes\mathrm{GSp}(V)$, with $V$ a rational symplectic
space of dimension $2g$. We use the algebraic chart of the compact
dual given by the graph of $\tau$ and the quotient coordinates
$(a,b)\mapsto a+\tau b$ in each copy, as in
\cite[\S 2.5, Proposition 2.8 and Example 2.9]{GaoAS}.
Here the first Betti coordinate has been multiplied by $\Delta$,
a rational change of basis as in \cite[(2.4)]{GaoAS}. Put
$\psi=(z_1,\ldots,z_m,\tau)$.

\begin{lemma}\label{lem:ax}
Let $D$ be an irreducible analytic germ through a very general point
of $T$, with nonconstant period map on $D$. If $\psi(D)$ satisfies
$q$ independent affine linear conditions in the indicated chart, then
$\dim D\leq t-q$. The conditions may be chosen after the point.
\end{lemma}
\begin{proof}
We first verify that the bi-algebraic closure of $\psi(D)$ is all of
$\mathcal X$. At the point in question the pure Mumford--Tate group
is full and every nonzero integral combination of the $P_i$ is
nontorsion. The latter follows by avoiding the zero loci of the
nonzero integral combinations. In real Betti coordinates $v\in V(\mathbf R)^m$
the mixed Hodge homomorphism is the conjugate of the pure one $h$
by translation by $v$, thus has values $((1-h(x))v,h(x))$.
A rational algebraic subgroup containing it projects onto the full
similitude group. Its intersection with $V^m$ is a submodule
$V\otimes W$, $W\subset\Q^m$, since the standard module is absolutely
irreducible. If $W$ is proper, push out by a nonzero integral row
annihilating $W$. The resulting group is the graph of an algebraic
cocycle $b$ on $\mathrm{GSp}(V)$ with values in $V$.
Commutation with $-1$ gives $2b(h')=(1-h')b(-1)$.
Evaluating the mixed homomorphism at $-1$ shows that the chosen
integral combination of the Betti coordinates equals $b(-1)/2$,
which is rational. This contradicts nontorsion.

Bi-algebraic subvarieties are weakly special
\cite[version 6, Theorem 8.1 and Corollary 8.3]{GaoWS}.
By \cite[Definition 3.9]{GaoAS},
a weakly special domain through our point comes from a subdatum
and a normal subgroup of its derived group. The preceding paragraph
forces the subdatum to have full group. As the period projection
varies, the normal subgroup projects onto $\mathrm{Sp}(V)$ by
simplicity of its Lie algebra. Its commutators with the vector group
then generate $V^m$. This proves the assertion on the closure.

Let $r$ be the dimension of the algebraic image closure of $T$ in
$\mathcal M$ under the moduli map with its $m$ sections.
Work on the open set where this map has rank $r$. Intersect the
affine conditions with the inverse image under $u$ of the algebraic
closure. Choose an irreducible analytic component $H$ containing the
image of the germ. Since $D\subset\psi^{-1}(H)$ and $\psi$ has local
fibers of dimension $t-r$, we have $\dim H\geq\dim D-(t-r)$.
The component still has full bi-algebraic closure. The weak
Ax--Schanuel inequality \cite[Theorem 3.5]{GaoAS} gives
\[
 r+(N_g+gm-q)\ \geq\
       \dim D-(t-r)+N_g+gm .
\]
This is the desired inequality.
\end{proof}

\subsection{The dimension estimate}
For a $k$-plane $L\subset U$, $1\leq k\leq g$, set
\[
  D_{x,L}=\{v\in T_xT:d\tau_x(v)L=0\},\qquad
  h_k=kg-\binom{k}{2}=N_g-\binom{g-k+1}{2}.
\]
In particular all tangent directions along a moduli fiber belong
to $D_{x,L}$. The integer $h_k$ is the rank of restriction of a
symmetric matrix to $L$, with values in $\Hom(L,U^\vee)$.

\begin{proposition}\label{prop:contact}
Suppose that through a very general point of $T$ there is no
positive-dimensional analytic germ on which $\tau$ and all
$\lambda^t z_i$ are constant for some fixed $0\ne\lambda\in U$.
Suppose also that for general $(x,L)$ there are
$0\ne\lambda\in L$ and $0\ne c\in\C^m$ satisfying
\begin{equation}\label{eq:relation}
         \left.\lambda^t\sum_{i=1}^m c_i\,dz_i\right|_{D_{x,L}}=0 .
\end{equation}
Then
\begin{equation}\label{eq:ctbound}
                     m\geq t-h_k-k+2 .
\end{equation}
\end{proposition}

\begin{proof}
All parameters below are allowed to vary. In affine charts normalize
one entry of $\lambda$ and one of $c$ to be one, taking $c_1=1$ after
permutation. Complete $\lambda$ to an ordered basis
$\lambda,\beta_2,\ldots,\beta_k$ of $L$. The annihilator of
$D_{x,L}$ is the image of the transpose of the restriction map.
Thus \eqref{eq:relation} is equivalent to the existence of
$b,\gamma_2,\ldots,\gamma_k\in U$ with
\begin{equation}\label{eq:relation-full}
  \lambda^t\sum_i c_i\,dz_i
       =\lambda^t d\tau\,b+\sum_{a=2}^k\beta_a^t d\tau\,\gamma_a
       \qquad\text{in }T_x^*T .
\end{equation}
For each solution of \eqref{eq:relation} the completions have dimension
$k(k-1)$. The affine space of coefficients on the right in
\eqref{eq:relation-full} has dimension at least $\binom k2$,
since the kernel contains all skew tensors in $L\otimes L$.

Take a component of this incidence over an open set of pairs $(x,L)$.
More explicitly, work where the restriction map has maximal rank.
The equations are analytic and polynomial in the auxiliary variables.
We may stratify the projective solution space of
\eqref{eq:relation} by the ranks of its projections and take a smooth
piece submersive onto an open set of pairs. Such a piece exists by
the hypothesis and the rank theorem, since countably many images of
smaller rank cannot cover an open set. Adjoining the completions and
the affine solutions gives a smooth space $I$ of dimension at least
\[
             t+k(g-k)+k(k-1)+\binom{k}{2}.
\]

Write $z_c=\sum_i c_i z_i$ and let
$Y=U^\vee\times U\times\C^{m-1}\times(U^\vee\times U)^{k-1}$.
On $I$ use the following map to the projectivized cotangent bundle
of $Y$, with the base and cotangent coordinates displayed in order:
\begin{equation}\label{eq:contact-map}
\begin{aligned}
  &\big(z_c-\tau b,\ b,\ (c_i)_{i>1},\
                    (\tau\gamma_a,\gamma_a)_{a>1}\big),\\
  &\big[\,\lambda,\ \tau\lambda,\ (-\lambda^t z_i)_{i>1},\
                     (-\beta_a,\tau\beta_a)_{a>1}\,\big].
\end{aligned}
\end{equation}
The pullback of the contact form is zero. Indeed, pairing the second
line with the differential of the first cancels the terms in $db$,
$dc_i$ and $d\gamma_a$ by symmetry of $\tau$, leaving exactly the
difference in \eqref{eq:relation-full}. The differential of the
contact form is symplectic on its kernel in a normalized chart.
The tangent image is isotropic there, so has dimension at most
$\dim Y-1=2gk+m-2$. A general local fiber consequently has dimension
at least
\begin{equation}\label{eq:ctfiber}
                       t-h_k-k-m+2 .
\end{equation}

Normalization of $\lambda$ recovers the entire cotangent representative.
In particular the fiber fixes $\lambda$, all the $\beta_a$, hence $L$,
and all remaining auxiliary variables. Projection to $T$ preserves its
dimension. On its projection the following quantities are fixed:
\[
        \tau|_L,\qquad z_c-\tau b,\qquad
                         \lambda^t z_i\quad(i>1).
\]
These impose $h_k+g+m-1$ independent affine conditions in the chart
of Lemma~\ref{lem:ax}. Indeed the first group has rank $h_k$,
the second solves for $z_1$, and the last uses the other rows
separately. Also $\lambda^t z_1$ is fixed by these conditions.
Choose the fiber through a smooth point of maximal rank above a very
general base point. If it has positive dimension, the first hypothesis
of the proposition forces the period projection to vary. By
Lemma~\ref{lem:ax} its dimension is at most $t-h_k-g-m+1$,
strictly less than \eqref{eq:ctfiber} since $k\leq g$.
Thus \eqref{eq:ctfiber} is nonpositive.
\end{proof}

\section{A quadratic bound for orbit degrees}\label{sec:quadratic}

For an irreducible subvariety $S$ of a moduli space, we say that $S$
is Hodge generic if the very general member has Mumford--Tate group
$\mathrm{GSp}_{2g}$. This includes the whole moduli space and the
Jacobian locus, as well as the hyperelliptic Jacobian locus
\cite[Remark 4.5]{MO}. We prove the following form of the estimate
before turning to sharpness.

\begin{theorem}\label{thm:varorbits}
Let $S\subset\Mod$ be Hodge generic of dimension $s$, and let $A$ be
very general in $S$. If an orbit of degree $n$ on $A$ or on any
power of $A$ contains a subvariety of dimension $d>0$, then
\begin{equation}\label{eq:mainorbit}
                     s+2d\leq 2g+2n-3 .
\end{equation}
\end{theorem}

\subsection{A vertical rigidity lemma}
We need to exclude analytic variation invisible to a single differential.
Let $\theta$ denote the class of a polarization.

\begin{lemma}\label{lem:vertical}
Suppose $\mathrm{MT}(A)=\mathrm{GSp}_{2g}$. Let $Z\subset A^n$ be
irreducible and suppose that on a dense open set $Z^\circ$ its tuples
represent a fixed zero-cycle class. For $0\ne\lambda\in H^0(A,\Omega^1_A)$
there is no nonconstant analytic arc in $Z^\circ$ along which
all $n$ coordinate pullbacks of $\lambda$ vanish.
\end{lemma}
\begin{proof}
Take the Zariski closure $W$ of the image of such an arc and a smooth
projective resolution $\widetilde W$. With $f_j$ the coordinate maps
on the resolution, put
\[
        T_W=\sum_j f_j^*:H^2(A,\Q)\longrightarrow H^2(\widetilde W,\Q).
\]
It kills $H^{2,0}(A)$ by the fixed-target trace argument of
Section~\ref{sec:trace}. Indeed on a dense open there is a common
witness after a generically finite cover, and the resulting vanishing
of forms extends by regularity. Its kernel is a rational Hodge
substructure. Hence it contains the whole primitive part of $H^2(A)$,
which for $g\geq2$ is an irreducible symplectic group module containing
$H^{2,0}(A)$. For $g=1$ the primitive part is zero.

For $\omega=\ii\lambda\wedge\overline\lambda$ we thus have
\[
      T_W[\omega]=c\,T_W\theta,\qquad
      c=\frac{\int_A\omega\,\theta^{g-1}}{\int_A\theta^g}>0.
\]
The class $T_W\theta$ has positive top self-intersection by the
projection formula for the product polarization restricted to $W$.
The semipositive form $\sum_j f_j^*\omega$ therefore has full rank
at some point. The locus where the regular one-forms $f_j^*\lambda$
span the cotangent space is Zariski open, by their maximal minors.
Intersecting it with the isomorphism locus of the resolution gives
a nonempty open set of $W$. The arc meets it, and must have zero
derivative on its inverse image. Analytic continuation gives constancy.
\end{proof}

\subsection{Two moving representatives}
We first treat $A$ itself. If $g=1$, the sum map on a fixed orbit
has countable image and its fibers have dimension $n-1$.
Thus $d\le n-1$, which suffices since $s\le1$.
Assume $g\ge2$ and work over a finite level cover of $S$.
There are countably many algebraic families of the following data:
a smooth open part of an irreducible $d$-fold $Y$ in $A^n$, its
coordinate maps, and witnesses for equality of its cycles with a
single reference cycle on a dense open part. Here $d$ and $n$ are
fixed. To see this, use Hilbert schemes for the closures and the
constructible witness images of Section~\ref{sec:trace}. Require that
one of the images be dense in a fiber, a constructible condition
by fiber dimension. On a fixed irreducible variety over $\C$ a
countable union of nondense constructible subsets cannot contain
an open set. Thus this procedure includes every orbit in the theorem.
Only dominant strata can meet a very general moduli point.

Take a generically finite multisection of a dominant stratum. After
shrinking and a finite base change we have a smooth base $S'$ of
dimension $s$ with immersive period map, a smooth family
$Y\to S'$ of relative dimension $d$ with geometrically irreducible
fibers, and the tuple map, immersive on each fiber. Put
\[
       T=Y\times_{S'}Y,\qquad t=s+2d .
\]
Denote the two tuples on $T$ by $x=(x_j)$ and $y=(y_j)$.
Over a dense open, up to an \'etale cover, they have a witness
for mutual rational equivalence. One can either combine the two
paths through their common reference or apply the trace to each
path separately. We use smooth local charts there.

Let $K_0\subset\Q^n$ be the space of rows $u$ for which
$\sum u_j x_j$ is constant along the general fiber of $Y\to S'$,
with denominators cleared. Equivalently its relative differential
is zero, since those fibers are connected and we work in characteristic
zero. The all-ones row belongs to $K_0$ by the sum map modulo torsion.
Use the ordinary positive definite dot product over $\Q$. Choose an
orthogonal basis $u_1,\ldots,u_e$ of $K_0^\perp$ with integral entries,
and complete it by integral orthogonal rows in $K_0$. Then
\begin{equation}\label{eq:rows-move}
  1\leq e\leq n-1,\qquad
  P_i=u_i\cdot x,\qquad P_{e+i}=u_i\cdot y\quad(1\leq i\leq e).
\end{equation}
These $m=2e$ sections are independent modulo torsion. A relation can
be differentiated separately along the two fibers, so each of the
two corresponding rows would belong to $K_0\cap K_0^\perp$.
The remaining rows give equal sections on the two copies, as they
are constant on the fibers.

We verify the first hypothesis of Proposition~\ref{prop:contact}.
At a very general point the fiber $A$ has full Mumford--Tate group.
An arc with constant $\tau$ lies over a fixed point of $S'$ locally.
If all $\lambda^t z_i$ are constant there, the pullbacks of
$\lambda$ by every coordinate of $x$ and $y$ vanish along the arc,
using the complementary constant rows as well. Lemma~\ref{lem:vertical}
applied separately to both projections makes the arc constant.
A positive-dimensional analytic germ would contain a nonconstant arc.

\subsection{The trace on a period slice}
Fix general $(t_0,L)$ with $L=\langle\alpha,\beta\rangle\subset U$
a two-plane. On $T$ fix the values of $\tau|_L$ at $t_0$. This gives
a smooth local submanifold with tangent space $D_{t_0,L}$,
by taking a pair where the rank of the restriction differential
is maximal. Write $w$ for the uniformizing fiber coordinate.
Both $\alpha^t dw$ and $\beta^t dw$ are absolute one-forms on the
abelian scheme over this submanifold. Indeed a lattice translation
changes the first by $\alpha^t d\tau\,b=0$ and similarly for the
second. The two forms are additive under addition of sections.

Apply the trace construction of Section~\ref{sec:trace} to their wedge
over this entire submanifold. The trace on the product of the witness
space with $\PP^1$ is pulled back from the witness space, so the traces
at the two endpoints agree. Both terms are needed, since the
reference representative also moves. We may pass to an \'etale
chart of the witness cover, since it was chosen on a dense open
\emph{before} choosing $L$. In orthogonal row coordinates the sum
of products has weights $1/(u_i\cdot u_i)$, by the inverse of the
orthogonal change of basis. The rows in $K_0$ cancel. Thus in
$\bigwedge^2 D_{t_0,L}^\vee$ we have
\begin{equation}\label{eq:quadratic-wedge}
      \sum_{i=1}^{2e} a_i(\alpha^t dz_i)\wedge(\beta^t dz_i)=0,
      \qquad a_i=(u_i\cdot u_i)^{-1},\quad a_{e+i}=-a_i
           \quad(1\leq i\leq e).
\end{equation}

Here is the linear algebra that passes from this identity to
\eqref{eq:relation}. Put $P_i=\alpha^t dz_i|_{D_{t_0,L}}$ and
$Q_i=\beta^t dz_i|_{D_{t_0,L}}$ in this paragraph only. If the $P_i$
are dependent we are done. Otherwise expanding
\eqref{eq:quadratic-wedge} in a basis starting with the $P_i$ shows
that every $Q_i$ belongs to their span, since every $a_i$ is nonzero.
The endomorphism $P_i\mapsto Q_i$ of this span has an eigenvector
$\sum c_i P_i$ of eigenvalue $\rho$. Taking
$\lambda=\beta-\rho\alpha$ gives \eqref{eq:relation}.

Since $h_2=2g-1$, Proposition~\ref{prop:contact} now gives
\[
                2n-2\ \geq\ 2e\ \geq\ s+2d-2g+1 .
\]

\subsection{Passage to powers}\label{sub:powers}
We show that for a very general $A$ as in the theorem, every
$d$-dimensional irreducible subvariety $Z$ of an orbit on $A^a$ maps
generically finitely onto its image under some integral projection
$A^a\to A$ applied to each coordinate. Write $F_i:Z\to A^n$ for the
individual projections. Choose an integral combination $F$ with
maximal generic differential rank $b$. It is enough to work on a
smooth open where $F$ is submersive onto an open in its image.
For general $z\in Z$, put $W=\im dF_z$, translated to the origin.
For every $i$,
\[
                       dF_{i,z}(\ker dF_z)\subset W.
\]
Indeed, the $(b+1)$-minors of $dF_z+t\,dF_{i,z}$ vanish identically
in $t$ by maximality and the infinitely many integral choices.
The linear terms, in bases putting $dF_z$ in rank normal form, give
the inclusion.

Keep $F(z)$ fixed and vary $z$ along an irreducible component of
a general fiber. The space $W$ stays fixed. Apply the trace identity
to a wedge of invariant forms on $A^a$, one from the integral
combination defining $F$ and one from the $i$-th factor.
Evaluating on a fiber tangent and an arbitrary tangent shows that
the fiber derivatives of $F_i$ lie in the fixed space
\[
     W'=\{u\in W:\ \textstyle\sum_{j=1}^n u_j\otimes w_j=0
                                \text{ for all }w\in W\}.
\]
If $F_i$ varies on the component, its differences generate a nonzero
abelian subvariety of $A^n$ with tangent space in $W'$. This follows
by taking sufficiently many sums of differences and using generic
smoothness onto their image. Since $\End^0(A)=\Q$, that subvariety
contains the image of $A$ under a nonzero integral column $(b_j)$,
by complete reducibility. Then $u=(b_jv)_j\in W'$ for $0\ne v\in T_0A$.
Taking $w=u$ contradicts $\sum b_j^2>0$. Hence all $F_i$ are constant
on each general fiber component, which implies $b=d$. Proper
pushforward preserves rational equivalence. This proves
Theorem~\ref{thm:varorbits} for every power.

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
Take $s=N_g$ in \eqref{eq:mainorbit}. A pencil on a curve mapping
nontrivially to $A^a$ gives a nonconstant family of effective cycles
by pushing forward the fibers of the pencil. Constancy would force
the curve image into a finite support. This gives the gonality
assertion. A dominant rational map from $X=A^a$ to $\PP^{ag}$ gives,
after resolution and pushforward, a family of dimension $ag$ in one
orbit. Over a suitable open the fibers have the specified degree and
their classes agree by pulling back points of $\PP^{ag}$ in the Chow
ring of the resolution. Their supports recover the point of $\PP^{ag}$.
\end{proof}

\section{Pencils on general Jacobians and sharp moduli bounds}
\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:hurwitz}]
A nonconstant curve in $A$ or in a power of $A$ with a pencil of
degree at most $n$ gives an orbit of dimension at least one. Thus
Theorem~\ref{thm:varorbits} gives $s\leq 2g+2n-5$. For the Jacobian
of a very general curve of genus $g\geq2$ we may use $s=3g-3$.
Here Torelli gives the dimension and \cite[Remark 4.5]{MO} gives the
Mumford--Tate group for $g\ge4$. In genera two and three the dimension
already equals $N_g$. Consequently the least possible degree of a
pencil on any curve mapping nontrivially to this Jacobian is at least
$\lfloor(g+3)/2\rfloor$. The Abel curve attains this by the classical
gonality theorem. We include the construction giving the upper bound,
as it also proves the asserted sharpness for all $g\geq 2n-2$.

Fix $n\geq2$ and $g\geq\max(2,2n-3)$. Take $n$ copies of the line
over a common projective line, each mapping by the identity. For
$2\leq i\leq n$, identify sheet $1$ with sheet $i$ over $a_i$
distinct points, all gluing values different, where
$\sum_{i=2}^n a_i=g+n-1$. The resulting connected nodal curve has
arithmetic genus $g$. Each node can be smoothed over the fixed line
by the model $uv=\epsilon$, $z=u+v$, for a local target coordinate $z$.
Indeed the two sheets on a surrounding annulus are given by the two
roots of $X^2-zX+\epsilon$ and glue to the unchanged sheets by $z$.
This produces smooth connected simple covers for nonzero small
parameters. The two new branch values have common transposition $(1i)$.

If $g\geq2n-2$, choose all $a_i\geq3$. A section of the pullback of
$\OO_{\PP^1}(2)$ on the nodal cover consists of quadratic sections
on the sheets agreeing at all the identified points. All are equal,
so the space has dimension three. If $g=2n-3$, take one $a_i=2$
and all others three, giving dimension four. Upper semicontinuity
gives the respective upper bounds on the smoothing. The simple
branch values vary freely in the Hurwitz space with the target fixed,
which has local dimension $2g+2n-2$ by the Riemann existence theorem.
For a fixed smooth curve $C$, the tangent space to its maps to
$\PP^1$ at $f$ is $H^0(C,f^*\OO_{\PP^1}(2))$. Since $C$ has finite
automorphism group, the image in $\mathcal M_g$ therefore has dimension
at least $2g+2n-5$ in the first case and $3g-3$ in the second.
In the first case the target automorphisms give the opposite inequality.
These dimension counts can be made on the open scheme of simple covers
using graphs with a finite level structure on the source.
For $n=\lfloor(g+3)/2\rfloor$ this proves dominance in either parity.

To verify the Hodge condition on the image, the same component
specializes to all hyperelliptic curves. Here are the details with branch
transpositions. Equal adjacent pairs can be permuted as blocks. One
can also replace a pair $(a,a)$ by $(bab,bab)$ in the presence of a
second pair $(b,b)$, leaving the latter in place: move the first
pair across one $b$ by Hurwitz moves $(x,y)\mapsto(y,yxy)$, then
move that $b$ across the new pair. Keep one pair of each type $(1i)$
and use those transpositions, which generate the symmetric group, to
conjugate all remaining pairs to $(12)$. The moves are paths of
distinct branch values and preserve the component. We obtain $g+1$
pairs of type $(12)$ and one pair of each type $(1i)$ for $i>2$.
Hold the first $2g+2$ branch points arbitrary and collapse each
remaining pair by the same local model. The resulting curve is the
hyperelliptic double cover with rational tails attached at single
points. Its stable model is the prescribed hyperelliptic curve.
The simple Hurwitz space is locally smooth up to finite quotients,
so the connected component used here is irreducible.

The hyperelliptic locus is Hodge generic \cite[Remark 4.5]{MO}.
For completeness the monodromy calculation works also in small genus.
Order $2g+2$ branch points along the real line. The lifts of the
first $2g$ intervals between consecutive points give cycles whose
intersection matrix has entries $\pm1$ between neighbors and zero
elsewhere. It has determinant one by expansion at an end. A half
twist gives a transvection in the lifted cycle, as is seen on the
double cover of a disc with two branch points, an annulus. The
connected chain therefore gives Zariski dense symplectic monodromy by
the Lie algebra calculation in Proposition~\ref{prop:cubic}.
A very general Jacobian in the component is therefore Hodge generic:
any rational Hodge group condition holding throughout a marked open
set continues analytically along a local branch up to a smooth
hyperelliptic limit. Equivalently, a proper special subvariety
containing the image would contain the limit locus as well.
Torelli preserves the dimension. Changing polarization type by the
finite isogeny choices in Section~\ref{sec:gal} preserves it too,
as well as the rational Hodge group and the existence of the curve
map. This proves sharpness.
\end{proof}

\subsection{Symmetric products}\label{sub:symmetric}
Write $C^{(k)}=\Sym^k C$ for the variety of effective divisors of
degree $k$ on $C$, and $\operatorname{cov.gon}(Y)$ for the covering
gonality of $Y$.

\begin{corollary}\label{cor:symmetric}
Let $C$ be a very general complex curve of genus $g\ge2$. For every
integer $k\ge1$,
\[
 \operatorname{cov.gon}(C^{(k)})=
 \begin{cases}
   \gon(C)=\lfloor(g+3)/2\rfloor & \text{if }1\le k\le g,\\
   1 & \text{if }k>g.
 \end{cases}
\]
\end{corollary}

\begin{proof}
For any smooth curve $C$ of genus $g\ge2$ and $1\le k\le g$, we have
\[
 \operatorname{cov.gon}(J(C))\le \operatorname{cov.gon}(C^{(k)})
                              \le \gon(C).
\]
Indeed, fixing $k-1$ points and moving the last one gives copies of
$C$ through every point of $C^{(k)}$. For the other inequality,
consider the Abel map $u_k\colon C^{(k)}\to\operatorname{Pic}^k(C)$,
whose fiber through $D$ is the complete linear system $|D|$.
A general $D$ imposes $k$ independent conditions on canonical
differentials. At each step one can choose the next point outside
the zero set of a nonzero differential vanishing at the points
already chosen. This gives $h^0(K_C-D)=g-k$, hence $h^0(D)=1$
by Riemann--Roch.

On any integral curve through such a $D$, the locus where
$h^0=1$ is dense and open. The restriction of $u_k$ to the curve
is therefore generically injective and, in characteristic zero,
birational onto its image. Identify $\operatorname{Pic}^k(C)$ with
$J(C)$ by translation. Translates of the image cover $J(C)$, giving
the lower bound. For very general $C$ the bounds agree by
Theorem~\ref{thm:hurwitz}.

If $k>g$, Riemann--Roch gives $\dim |D|\ge k-g\ge1$ for every
$D$. A line in $|D|$ through $D$ gives the required rational curve.
\end{proof}

For $k=g$ the Abel map is birational, since Riemann--Roch also
gives surjectivity. Bastianelli and Picoco \cite[Remark 3.8]{BP}
ask whether $\operatorname{cov.gon}(C^{(g)})=\gon(C)$ for very
general $C$ of genus $g\ge5$. They record the cases $2\le g\le4$
and the formula for $k>g$. For $k<g$ earlier results allow special
curves as well. Bastianelli \cite[Theorem 1.6]{Ba} treats $k=2$,
and Bastianelli and Picoco \cite[Theorem 1.1]{BP} treat $k=3,4$
apart from the triples $(k,g,\gon(C))=(3,4,3)$ and $(4,5,4)$.

\section{Higher moments and powers of divisors}\label{sec:moments}

For a complex abelian variety $A$ put $V_A=A(\C)\otimes_\Z\Q$ and
denote the image of $x$ by $\bar x$. For a formal rational combination
$Z=\sum_j b_j[x_j]$ define its $k$-th moment by
\[
             M_k(Z)=\sum_j b_j\bar x_j^k\in\Sym^k V_A.
\]
This definition is made on cycles. We will bound the number of
independent points needed for a nonzero moment of a cycle rationally
equivalent to zero. The \emph{support dimension} of a tensor in
$\Sym^k V_A$ is the least dimension of a rational subspace $W$
whose $k$-th symmetric power contains it. Equivalently this is the rank
of contraction by all tensors of order $k-1$, as is seen by completing
a basis of the image of contraction.

\begin{lemma}\label{lem:exterior}
Let $L,E,F$ be complex vector spaces of dimensions $k,m,f$ with
$k,m\ge1$, and
let $B:L\otimes E\to F$ kill no nonzero decomposable tensor.
The map
\[
           \bigwedge^k L\otimes\Sym^k E\longrightarrow\bigwedge^k F,
\quad
 (l_1\wedge\cdots\wedge l_k)\otimes x^k
             \longmapsto B(l_1,x)\wedge\cdots\wedge B(l_k,x)
\]
is injective.
\end{lemma}
\begin{proof}
The projective kernel misses the Segre variety, so $f\ge k+m-1$.
A general projection to dimension $k+m-1$ keeps the kernel disjoint
from the Segre variety, by the dimension of its image. We may assume
$f=k+m-1$. On $\PP(L)$ the bundle
$D=E\otimes\OO(-1)$ injects into $F\otimes\OO$ with quotient of
rank $k-1$. The exterior power resolution of the zero $k$-th exterior
power of this quotient is
\[
 0\to\Sym^kD\to\Sym^{k-1}D\otimes F\to\cdots
       \to D\otimes\bigwedge^{k-1}F\to\bigwedge^k F\otimes\OO\to0.
\]
It is exact by local splitting and the homogeneous Koszul complex.
For $k>1$ the intermediate terms are acyclic, giving a natural isomorphism
$\bigwedge^k F\simeq\Sym^k E\otimes H^{k-1}(\OO(-k))$.
For any line $E_x=\C x\subset E$ apply the same resolution to
$D_x=E_x\otimes\OO(-1)\subset F_x\otimes\OO$, where
$F_x=B(L,x)$. The inclusions define a map of complexes.
By naturality the line
$\bigwedge^k F_x$ corresponds to $x^k$ times the last cohomology
factor. These lines therefore span $\bigwedge^k F$. The displayed
map is surjective and the dimensions agree. For $k=1$ the assertion
is immediate.
\end{proof}

\begin{theorem}\label{thm:moments}
Let $A$ be very general in a Hodge generic subvariety of dimension
$s$ as in Theorem~\ref{thm:varorbits}. Suppose $Z$ represents zero
in $\CH_0(A)_\Q$. For $2\leq k\leq g$, if $M_k(Z)\ne0$, its
support dimension $m$ satisfies
\[
                          m\ge s-h_k-k+2 .
\]
In particular on a very general abelian $g$-fold one has
$m\ge\binom{g-k+1}{2}-k+2$.
\end{theorem}
\begin{proof}
Clear the coefficients and separate positive and negative parts.
Choose actual points $w_1,\ldots,w_l$ forming a rational basis of
the span of the coordinates in $V_A$, with the first $m$ spanning
the support of $M_k(Z)$. This is possible by clearing denominators
in a change of basis. Express the $\bar x_j$ in this basis with
rational coefficients $a_{ji}$. After multiplying by an integer,
each resulting relation is an equality of actual points.

We spell out the spread involved here. Include the $w_i$, the points
$x_j$, the integral equalities and a witness \eqref{eq:path} in the
parameter space. The possible coefficients, multipliers and Hilbert
polynomials are countable. Stratify the resulting varieties into
smooth pieces either submersive over an open of the given moduli
subvariety or with nondense image. A very general point avoids the
latter images. Through the specified data take an algebraic slice
transverse to the fibers on the relevant smooth piece. The slice has
dimension $s$ and is generically finite over the moduli image.
The $w_i$ stay independent at its generic point, since any integral
relation holding there would hold at the specified point as well.
Thus on this smooth base all the relations used in the basis
calculation persist.

Fix general $(t_0,L)$, $\dim L=k$, and work on the local slice with
$\tau|_L$ fixed, as in Section~\ref{sec:quadratic}. The trace of
the wedge of the $k$ absolute forms $\lambda_a^t dw$ from a basis of
$L$ has equal endpoint values. The proof in Section~\ref{sec:trace}
applies to global absolute forms of every positive degree: descent
and extension use the same codimension-one calculation, and a
holomorphic form on the product with $\PP^1$ comes from the other
factor. On the slice, the value of a one-form at $x_j$ is
$\sum_i a_{ji}\lambda_a^t dz_i$, where $z_i$ is a logarithm of $w_i$.
Indeed lattice terms disappear when paired with $L$.
By multilinearity the trace identity says exactly that the map of
Lemma~\ref{lem:exterior} kills the tensor given by $M_k(Z)$ in the
chosen basis, with
\[
 B(\lambda,c)=\left.\lambda^t\sum_{i=1}^m c_i dz_i
                                      \right|_{D_{t_0,L}}.
\]
Only the first $m$ columns occur because the tensor is supported there.
The lemma gives \eqref{eq:relation}. The first hypothesis of
Proposition~\ref{prop:contact} holds by generic finiteness over moduli.
This proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}]
We begin on $A$ itself. In both cases the Mumford--Tate group is
full, so the N\'eron--Severi group has rank one. Intersection with
$\theta^{g-k}$ shows that a divisor with zero $k$-th power must
belong to $\operatorname{Pic}^0$. Write it as $D_x$, the image of
$x\in A$ under a polarization isogeny $A\to\widehat A$. We have
\[
 D_x^k=0\quad\Longleftrightarrow\quad
 ([x]-[0])^{*k}
    =\sum_{j=0}^k(-1)^{k-j}\binom{k}{j}[jx]=0
                         \quad\text{in }\CH_0(A)_\Q,
\]
where $*$ denotes the Pontryagin product
\cite[Lemma 1.7]{Vo}, \cite[Lemma 3.18]{Vo26}.
Indeed the Chow Fourier transform takes $[x]-[0]$ to
$\exp(c_1(\mathcal P_x))-1$ on the dual abelian variety. Pullback by
the polarization isogeny is injective over $\Q$ by push-pull, and
takes this expression to $D_x$ times a unit.
The $k$-th moment is $k!\bar x^k$ by finite differences. If $x$ is
nontorsion it has support dimension one, contrary to
Theorem~\ref{thm:moments} when $\binom{g-k+1}2\ge k$.
On a very general Jacobian, the same argument for $k=2$ gives
$m\ge(3g-3)-(2g-1)=g-2$, which excludes a nonzero square tensor
of support dimension one for $g\ge4$.

For a divisor on $A^a$, pull back along all maps
$x\mapsto (b_1x,\ldots,b_ax)$ for $b\in\Z^a$. All these pullbacks
are torsion by what we just proved. Under the product polarization,
the rational N\'eron--Severi group of $A^a$ identifies with symmetric
$a\times a$ matrices over $\Q$, since $\End^0(A)=\Q$.
A class with matrix $M$ pulls back to the class with coefficient
$b^tMb$, so $M=0$. In $\operatorname{Pic}^0(A^a)$ the restrictions
to the $a$ individual factors determine the line bundle. This proves
the assertion for powers.
\end{proof}

\begin{corollary}\label{cor:origin}
Let $X$ be any positive power of a very general $A$ in $\Mod$ and
$1\leq n\leq\binom{g-1}2$. An effective zero-cycle of degree $n$
with integral multiplicities represents $n[0]$ in $\CH_0(X)_\Q$
if and only if its support consists of torsion points.
\end{corollary}
\begin{proof}
By projection to the factors it suffices for necessity to work on $A$.
The sum of the $n$ coordinates is zero in $V_A$.
Their sum of squares thus has support dimension at most $n-1$.
Theorem~\ref{thm:moments} in degree two forces the sum of squares to
vanish. Apply the square of each rational linear functional on the
span. All coordinates vanish in $V_A$. Conversely, on any abelian
variety a torsion point $x$ satisfies $[x]=[0]$ over $\Q$, by
\cite[Lemma 1.7]{Vo} for $k=1$. Taking the Pontryagin product with
$[y]$ gives $[x+y]=[y]$.
\end{proof}

\begin{corollary}\label{cor:small}
Let $X$ be any positive power of a very general $A$ in $\Mod$.
Suppose $1\le n\le g$ and
\[
                      \binom{g-n+1}{2}\ge 2n-2 .
\]
This includes the range $2n\le g$. Two effective zero-cycles of degree
$n$ with integral multiplicities have the same class in $\CH_0(X)_\Q$
if and only if their points can be paired, with multiplicities, so
that each difference is torsion.
\end{corollary}
\begin{proof}
First take $X=A$. The assertion for $n=1$ follows from the sum map
and torsion translation. For $n\geq2$ denote the tuples by $x,y$ and subtract
a common mean by translating both cycles, using divisibility of
$A(\C)$. Their first moments now vanish. The difference of the
second moments has support dimension at most $2n-2<\binom{g-1}2$,
hence is zero. The two rational spans are equal, by applying squares
of functionals annihilating either span, and have dimension at most
$n-1$. Here for $n=2$ the hypothesis forces $g\ge4$, giving the
strict inequality used above. For $3\leq k\leq n$ we have
$\binom{g-k+1}{2}\geq 2n-2\geq k+n-2$.
Theorem~\ref{thm:moments} gives equality of all moments up to degree
$n$. Newton's identities in the symmetric algebra of the common span
give $\prod_j(T-\bar x_j)=\prod_j(T-\bar y_j)$. Factoring over its
fraction field proves the matching.

For $X=A^a$, project the cycles by an integral row $b$ to $A$.
Choose $b$ so that all nontorsion differences between the given
points stay nontorsion. Each such difference forbids a proper
rational linear subspace of $\Q^a$, and there are only finitely many.
The matching after projection therefore works on $X$. The converse
follows from torsion translation.
\end{proof}

\section{Algebraic points on the generic abelian variety}\label{sec:genericpoints}

The contact estimate has another application in which the two-form
identity comes from the Galois action. Assume $g\ge4$. Let $S_0$
be a connected component of a fine moduli space of polarized abelian $g$-folds of
type $\delta$ with full level structure, and let $S\to S_0$ be any
connected finite \'etale cover. Write $K=\C(S)$, let $A/K$ be the
generic fiber of the pulled back universal family, and put
$G_K=\Gal(\overline K/K)$. For principal polarizations and full
symplectic level $N\ge3$, the rational sections over $S_0$ are
precisely the $N$-torsion sections by Silverberg \cite{Si},
as recalled in \cite[Theorem~2.8]{FP}.

Here we allow a multisection and ask how many conjugates are needed
to obtain a nontorsion point. For instance the bound below gives
at least $37$ conjugates in dimension ten. In
Section~\ref{sec:quadratic} we used two independently moving tuples.
Here an invariant Hermitian form pairs one representation with its
coefficient conjugate, so a single Galois orbit supplies both sets
of logarithms in the two-form identity.

\begin{theorem}\label{thm:genericpoints}
Suppose $g\ge4$. Every nonzero finite dimensional $G_K$-stable
subspace $W\subset A(\overline K)\otimes_\Z\C$ satisfies
\[
             \dim W\ge\binom{g-1}{2}.
\]
In particular each nontorsion point $P\in A(\overline K)$ satisfies
\[
                   [K(P):K]\ge 1+\binom{g-1}{2}.
\]
There is no restriction on the ramification of $K(P)/K$.
\end{theorem}

\subsection{The invariant two-form}
Write $S^{\rm an}=\Gamma\backslash\mathfrak H_g$ in the coordinates
of Section~\ref{sec:contact}. Here $\Gamma$ is commensurable with
$\mathrm{Sp}_{2g}(\Z)$ in $\mathrm{Sp}_{2g}(\Q)$. Indeed the
lattice for type $\delta$ is commensurable with the standard one,
and their common stabilizer has finite index in each stabilizer.
To see this, place the second lattice between an integral multiple
of the first and its reciprocal multiple. The possible intermediate
lattices form a finite set, and one can also interchange the two. Level structures
and the cover $S$ only pass to subgroups of finite index.

Put $m=\dim W$. The action on $W$ factors through a finite group.
Choose a basis $w_i$ orthonormal for an invariant Hermitian metric,
and write $\overline w_i$ for conjugation of the coefficients in
the complexified point group. The tensor
$\sum_i w_i\otimes\overline w_i$ is invariant. On an unbranched
chart take local logarithms of the finitely many actual points
involved, and form their complex linear combinations $z_w$.
For a plane $L\in\Gr(2,U)$ and $\alpha\in L$ set
\[
  B_\alpha(w)=\alpha^t dz_w|_{D_L},\qquad
  D_L=\{H\in\Sym^2 U^\vee:HL=0\}.
\]
This is well defined in $D_L^\vee=\Sym^2(U/L)$ since periods and
torsion contribute zero. We claim that
\begin{equation}\label{eq:mod-zero}
     F(\tau)(L;\alpha,\beta)=
       \sum_{i=1}^m B_\alpha(w_i)\wedge B_\beta(\overline w_i)=0
                         \qquad(\alpha,\beta\in L).
\end{equation}

Let $\mathcal S,\mathcal Q$ be the tautological subbundle and
quotient on $\Gr(2,U)$. The expression takes values in the finite
dimensional rational $\mathrm{GL}(U)$-module
\[
 \mathcal H=H^0\big(\Gr(2,U),(\mathcal S^\vee)^{\otimes2}
                          \otimes\bigwedge^2\Sym^2\mathcal Q\big).
\]
It is single valued on Siegel space by the invariance of the tensor.
To see holomorphicity across a branch divisor, take the normalization
in a finite Galois extension defining all the points. Above a general
point of the divisor the sections extend by properness, and local
logarithms exist near each point of the finite fiber. Before
restricting the tangent directions to $D_L$, take the average of
$\sum_i\alpha^t dz_{w_i}\wedge\beta^t dz_{\overline w_i}$ over
the local sheets. This normalized analytic trace extends
holomorphically. Indeed in a chart $t=v^e$
the sum over branches kills all negative powers in the coefficients,
since a term involving $dv$ acquires at worst $v^{1-e}$ and there
is at most one such factor. Restricting to $D_L$ recovers the
given tensor, as all branches agree there. The remaining extension
follows by Hartogs.

For $\gamma=\left(\begin{smallmatrix}A'&B'\\ C'&D'\end{smallmatrix}\right)
\in\Gamma$ write $\tau'=\gamma\tau$ and $J=C'\tau+D'$. Then
\[
 d\tau'=J^{-t}d\tau J^{-1},\qquad
 dz'=J^{-t}dz-d\tau'\,C'z
\]
up to a period derivative. With $L'=JL$ and $\alpha'=J\alpha$ the
extra terms disappear on the corresponding tangent space. Thus
$F(\gamma\tau)=\rho(J)F(\tau)$ for the indicated action $\rho$
on $\mathcal H$.

\subsection{Vanishing on elliptic factors}
We include the Fourier argument at the boundary. Both $F$ and
every rational symplectic translate
$\rho(C'\tau+D')^{-1}F(\gamma\tau)$ are modular for groups
commensurable with $\mathrm{Sp}_{2g}(\Z)$. Each admits a Fourier
expansion by periodicity under a multiple of the integral symmetric
matrices. Only positive semidefinite indices $T$ can occur.
Indeed, if $T$ has a negative direction, choose integral columns
$x,y$ with $x^tTx<0$, $y\ne0$ and $y^tx=0$.
For some positive integer $b$ all substitutions
$\tau\mapsto D_j\tau D_j^t$, $D_j=1+jbxy^t$, $j\in\Z$, belong to
the group. With the convention $\exp(2\pi\ii\Tr(T\tau))$ for
the Fourier term, the coefficient at $D_j^t T D_j$ is
$\rho(D_j^{-t})^{-1}$ times the coefficient at $T$. This is
polynomial in $j$, since $D_j$ is unipotent. But
$\Tr(D_j^t T D_j)$ tends to $-\infty$ quadratically. Integration
on the real period torus at imaginary part $I_g$ bounds this
coefficient by a constant times $\exp(2\pi\Tr(D_j^t T D_j))$.
The polynomial vanishes, including at $j=0$.

Restrict to $\tau=\operatorname{diag}(s,\tau_0)$ and evaluate at
$L=\langle e_1,e_2\rangle$, $\alpha=e_1$, $\beta=e_2$. Under the
first elliptic group $J=\operatorname{diag}(cs+d,1,\ldots,1)$.
It acts trivially on $U/L$, so each resulting coordinate has
elliptic weight $-1$ for a subgroup of finite index.
In the normally convergent Fourier expansion each frequency in
$s$ is $T_{11}\ge0$.
The same argument after changing the cusp proves holomorphicity
at every cusp. Such a form $f$ is zero, since
$(\operatorname{Im}s)^{-1/2}|f(s)|$ tends to zero at the cusps
and its logarithm is strictly subharmonic away from its zeros.

This vanishing holds for all rational symplectic translates, and
hence by density for all real ones. The real group acts transitively
on Siegel space. For any prescribed $\tau$ choose a real symplectic
matrix taking $\ii I_g$ to $\tau$ and precompose with the stabilizer
of $\ii I_g$. The stabilizer's factors of automorphy range over the unitary
group, which is Zariski dense in $\mathrm{GL}(U)$. Since $\rho$ is
algebraic, vanishing follows for all ordered independent pairs
in every plane, proving \eqref{eq:mod-zero} by bilinearity.

\begin{proof}[Proof of Theorem~\ref{thm:genericpoints}]
Suppose $m<\binom{g-1}{2}$. Proposition~\ref{prop:contact} applies
also to $m$ independent constant complex combinations of logarithms
of independent points on a generically finite cover. Indeed one
uses the original points in Lemma~\ref{lem:ax}. The affine conditions
on the combinations have the same codimension since the matrix
of coefficients has full row rank. The period map is locally
immersive at a general point, so the hypothesis on constant periods
is automatic.

Apply this observation to $W$ and its coefficient conjugate
$\overline W$, using a rational basis of the points involved and
clearing denominators. Since $N_g-h_2=\binom{g-1}{2}$, for general
$(\tau,L)$ every $0\ne\alpha\in L$ gives an injective map $B_\alpha$
on each of the two spaces. Indeed on each chart the locus admitting
a relation is closed by properness of the projection in the
projective parameters of \eqref{eq:relation}. If it contained an
analytic open, the proof of Proposition~\ref{prop:contact} on that
open would give $m\ge N_g-h_2$.
Fix $0\ne\beta\in L$. Expanding \eqref{eq:mod-zero} in a basis
starting with the independent $B_\beta(\overline w_i)$ shows that
\[
             B_\alpha(W)=B_\beta(\overline W)
                            \qquad(0\ne\alpha\in L).
\]
Thus $B_\alpha|_W$ is a pencil of square matrices invertible for
every $[\alpha]\in\PP L$. Its determinant is a homogeneous polynomial
of positive degree $m$ in two variables, a contradiction.

In particular the complexified point space has no nonzero invariant
vector. The sum of the conjugates of $P$ is therefore zero in that
space. If $P$ is nontorsion their span has dimension between
$\binom{g-1}{2}$ and $[K(P):K]-1$, as required.
\end{proof}

\begin{corollary}\label{cor:etale-degree}
Let $K_\infty$ be the compositum of the function fields of all
connected finite \'etale covers of $S$. Then every nontorsion point
has degree at least $1+\binom{g-1}{2}$ over $K_\infty$, and
$A(K_\infty^{\ab})=A(\overline K)_{\rm tors}$.
\end{corollary}
\begin{proof}
The dimension bound persists over $K_\infty$. Indeed a finite
Galois extension defining a list of points determines the action
on their orbits, and the image of $G_{K_\infty}$ in this finite
group is attained at a finite \'etale stage by compactness.
The stages are directed by taking connected components of fiber
products. Hence
the same argument with conjugates gives the degree bound. A
nontorsion point over a finite abelian extension of $K_\infty$
would yield a nonzero sum of characters in the complexified point
space, contradicting the dimension bound. All torsion is already
over $K_\infty$ because the torsion schemes are finite \'etale.
\end{proof}

\begin{corollary}\label{cor:pencil-field}
Let $K'$ be either $K$ or $K_\infty$, put $B=\binom{g-1}{2}$ and
let $F/K'$ be a finite extension of degree $e$, possibly ramified.
\begin{enumerate}
\item If $e<B$, then every point of $A(F^{\ab})$ is torsion.
If $e\le B$, every nontorsion point has degree at least
$1+\lceil B/e\rceil$ over $F$.
\item Let $C/F$ be a smooth projective geometrically connected curve
with a nonzero homomorphism $J(C)\to A_F$ defined over $F$.
Every nonconstant $F$-map $C\to\PP^1_F$ of degree $n$ satisfies
\[
                       e(n-1)\ge B .
\]
\end{enumerate}
\end{corollary}
\begin{proof}
The translates of a nonzero $G_F$-stable subspace of dimension $r$
span a $G_{K'}$-stable subspace of dimension at most $er$.
Thus $r\ge\lceil B/e\rceil$. For $e<B$ this excludes characters.
For $e\le B$ there are no nontorsion $F$-points by the point degree
bound over $K'$. The sum of the conjugates over $F$ is therefore
torsion, giving the stronger degree bound over $F$ as before.

For the second assertion take a fiber $D$ over an $F$-point of
the line. The map $p\mapsto[np-D]$ followed by the homomorphism
is nonconstant, since differences of points generate the Jacobian.
Only countably many geometric points of $C$ can map to torsion.
As $F$ is uncountable, some $F$-rational value of the pencil avoids
all their images on the line. A point above this value yields a
nontorsion point of degree at most $n$ over $F$. This proves the
claim for $e\le B$. For $e>B$ it follows from $n\ge2$, since the
Jacobian is nonzero.
\end{proof}

\end{document}